%% file: lowdeg-recovery.tex
\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,patterns,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Low-degree hardness of recovery below the Kesten-Stigum threshold in planted 3-SAT},pdfauthor={Yan Ru Pei},pdfkeywords={planted satisfiability, low-degree polynomials, Kesten-Stigum threshold, weak recovery, information-computation gap}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Open problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}

\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\MMSE}{\operatorname{MMSE}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\Slots}{\mathcal S}
\newcommand{\Ff}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\hc}{\hat c}

\newcommand{\KL}{\mathrm{KL}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Low-degree hardness of recovery below the Kesten--Stigum\\ threshold in planted 3-SAT}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\\
\small ORCID: \href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026}

\begin{document}
\maketitle

\input{sec-abstract}

\input{sec-intro}
\input{sec-model}
\input{sec-gauge}
\input{sec-certificate}
\input{sec-mobius}
\input{sec-blocks}
\input{sec-analytic}
\input{sec-proof}
\input{sec-it}
\input{sec-discussion}

\section*{Acknowledgments}

This research received no specific funding.

\section*{Statements and declarations}

\paragraph{Use of AI tools.} AI tools were used in the preparation and writing of this manuscript.

\paragraph{Conflict of interest.} The author declares no conflict of interest.

\paragraph{Data availability.} Data sharing is not applicable to this article, as no datasets were generated or
analysed during the current study. The numerical values in Section~\ref{sec:it} are obtained by numerically solving
the equations stated there.

\input{refs}

\end{document}

%% file: sec-abstract.tex
\begin{abstract}
In planted random 3-SAT a uniformly random assignment $x^*$ is hidden and about $\alpha n$ clauses satisfied by
$x^*$ are revealed. When literal signs carry no single-variable information about $x^*$, the exchangeable plantings
form a one-parameter family (Barthel et al.) with pairwise literal correlation $\lambda=(4p_0-1)/3$ and
Kesten--Stigum parameter $\kappa=6\alpha\lambda^2$. Above $\kappa=1$ weak recovery is efficient in an ordered-triple
variant (Liu--Mohanty--Raghavendra); below it, Kunisky rules out low coordinate-degree detection. We prove the
recovery counterpart: for $p_0<\frac14$ there are $\delta,C>0$, depending only on $|\lambda|$, such that every
function of coordinate degree $D\le n^\delta$ has squared correlation with $x_1^*x_2^*$ at most
$\frac1n(1+CD^C/n)\sum_{t=1}^D\kappa^t$, for all large $n$. The bound covers the satisfiable plantings, whose clause
laws have zero entries, and their noisy versions. For $p_0>p_*\approx0.12121$, weak recovery is
information-theoretically possible in a window of densities below the threshold. The proof finds a closed form for
the Sohn--Wein certificate after a gauge transformation.

\medskip\noindent\textbf{Keywords:} planted satisfiability; low-degree polynomials; Kesten--Stigum threshold; weak
recovery; information--computation gap.

\noindent\textbf{MSC2020:} 68Q87 (primary); 68Q17 (secondary).
\end{abstract}

%% file: sec-intro.tex
\section{Introduction}\label{sec:intro}

\subsection{Planted 3-SAT without a field}

A planted random 3-SAT instance hides a uniformly random assignment $x^*\in\{\pm1\}^n$ and reveals a random
formula of about $\alpha n$ clauses, each satisfied by $x^*$. The statistical question is how well $x^*$ can be
estimated from the formula; the computational question is how well it can be estimated efficiently. The answer
depends on how the literal signs of a clause are drawn given $x^*$. Record, for a clause on three variables, its
\emph{truth pattern} $t\in\{\pm1\}^3$, where $t_k=+1$ if the $k$-th literal is true under $x^*$. A planting is a law
$Q$ of $t$ supported on $\{\pm1\}^3\setminus\{(-,-,-)\}$. If $Q$ has a \emph{field}, $\E_Qt_k\ne0$, then the sign
with which a variable appears is itself correlated with its planted value, and this is visible already to
degree-one statistics. We consider the zero-field case. For exchangeable plantings, Lemma~\ref{lem:classification}
shows that zero field forces the one-parameter family constructed by Barthel, Hartmann, Leone, Ricci-Tersenghi,
Weigt and Zecchina~\cite{Barthel2002}, the \emph{CDC planting} (for clause distribution control):
\begin{equation}\label{eq:cdc}
\begin{gathered}
Q(+++)=p_0,\qquad Q(---)=0,\\
Q(t)=\tfrac{1-4p_0}{6}\ \text{if $t$ has one entry $-1$},\qquad
Q(t)=\tfrac{1+2p_0}{6}\ \text{if $t$ has two entries $-1$},
\end{gathered}
\end{equation}
with $p_0\in[0,\frac14]$. Its pairwise literal correlation is $\lambda:=\E_Qt_1t_2=(4p_0-1)/3$, which is negative
for $p_0<\frac14$, and its cubic coefficient is $\tau:=\E_Qt_1t_2t_3=4p_0$. At $p_0=0$ the law is uniform on the
not-all-equal patterns (planted NAE-3-SAT with random negations), and at $p_0=\frac14$ it is uniform on the
even-parity patterns (planted 3-XOR-SAT).

We work at linear density in the independent-slot form: each of the $\binom n3$ three-element sets of variables
independently carries one clause with probability $\pi=\alpha n/\binom n3$, whose signs are drawn so that the truth
pattern has law $Q$ (Definition~\ref{def:model}). A variable lies in about $3\alpha$ clauses, each with two other
variables, and a clause transmits a pair correlation $\lambda$. The Kesten--Stigum (KS) parameter of the associated
branching process~\cite{KestenStigum1966} is therefore
\[
\kappa:=6\alpha\lambda^2,\qquad\text{and }\kappa<1\iff\alpha<\alpha_{\rm KS}(p_0):=\frac{3}{2(1-4p_0)^2}.
\]
Krzakala, M\'ezard and Zdeborov\'a~\cite{KMZ2014} analysed this family with the cavity method and delineated a
region of the $(p_0,\alpha)$ plane where they expect configurations correlated with the planted one to be hard to
find. This paper gives rigorous evidence of that kind below the KS threshold, in the low-degree framework.

\subsection{The main result}

Write $Y=(Y_S)_S$ for the instance, one coordinate per three-set $S$; a coordinate is either empty or the sign vector
of the clause on $S$. A function of $Y$ has \emph{coordinate degree} at most $D$ if it is a sum of functions each of
which depends on at most $D$ coordinates; this includes all polynomials of degree at most $D$ in the indicator
variables of clauses. Following Schramm and Wein~\cite{SchrammWein2022} and Sohn and Wein~\cite{SohnWein2025}, the
degree-$D$ correlation with a scalar estimand $x$ is
\[
\Corr_{\le D}(x):=\sup_{f}\frac{\E[f(Y)\,x]}{\sqrt{\E[f(Y)^2]\,\E[x^2]}},
\]
the supremum being over nonzero $f$ of coordinate degree at most $D$. It determines the degree-$D$ minimum mean
squared error, $\MMSE_{\le D}=(1-\Corr_{\le D}^2)\E[x^2]$. Since $x^*$ and $-x^*$ are equally likely when $p_0=0$,
we use the sign-blind estimand $x_1^*x_2^*$, as for the two-community stochastic block model. We also treat the noisy
($\eta$-resampled) versions, in which the sign pattern of each clause is resampled uniformly with probability $\eta$;
they replace $Q$ by $Q_\eta=(1-\eta)Q+\eta/8$, $\lambda$ by $\lambda_\eta=(1-\eta)\lambda$ and $\tau$ by
$\tau_\eta=(1-\eta)\tau$. For $\eta>0$ the planted assignment no longer satisfies every clause.

\begin{theorem}[low-degree hardness of recovery]\label{thm:main}
Fix $p_0\in[0,\frac14)$, $\eta\in[0,1)$ and $\alpha>0$, and put $\lambda_\eta=(1-\eta)(4p_0-1)/3$ and
$\kappa_\eta=6\alpha\lambda_\eta^2$. There are constants $\delta,C>0$ depending only on $|\lambda_\eta|$, and $n_0$
depending only on $\alpha$ and $|\lambda_\eta|$, such that for all $n\ge n_0$ and all integers $1\le D\le n^\delta$,
\begin{equation}\label{eq:main}
\Corr_{\le D}(x_1^*x_2^*)^2\le\frac1n\Bigl(1+\frac{CD^C}{n}\Bigr)\sum_{t=1}^D\kappa_\eta^t .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:below-ks}
In the setting of Theorem~\ref{thm:main}, suppose $\kappa_\eta\le1$. Then, after decreasing $\delta$ if necessary,
for all $n\ge n_0$ and $1\le D\le n^\delta$,
\[
\Corr_{\le D}(x_1^*x_2^*)^2\le\frac{1+C}{n}\min\Bigl\{D,\frac1{1-\kappa_\eta}\Bigr\},\qquad
\MMSE_{\le D}\ge\Bigl(1-\frac{(1+C)D}{n}\Bigr)\MMSE_{\le0}.
\]
In particular $\Corr_{\le D}(x_1^*x_2^*)\to0$ and $\MMSE_{\le D}=(1-o(1))\MMSE_{\le 0}$ for $D\le n^\delta$.
\end{corollary}

\begin{proof}
Take $\delta\le1/C$, so that $CD^C/n\le C$, and use $\sum_{t\le D}\kappa_\eta^t\le\min\{D,(1-\kappa_\eta)^{-1}\}$ and
$\MMSE_{\le0}=\E[(x_1^*x_2^*)^2]=1$.
\end{proof}

\paragraph{How to read the bound.} The leading term $\frac1n\sum_t\kappa_\eta^t$ is the contribution of chains of
$t$ clauses linking variables $1$ and $2$, each clause meeting the next in one variable
(Proposition~\ref{prop:null}): this is the self-avoiding-path statistic that drives the KS threshold. The bound has
the same form as the bound of Sohn and Wein for the stochastic block model~\cite[Theorem~2.8(a)]{SohnWein2025}. For
$\kappa_\eta>1$ it becomes vacuous once $D$ is of order $\log n/\log\kappa_\eta$, which is where path statistics
start to succeed. The constants deteriorate as $p_0\to\frac14$ or $\eta\to1$, where $\lambda_\eta\to0$. Near
$p_0=\frac14$ this is to be expected: two clauses $\{1,a,b\}$ and $\{2,a,b\}$ carry information about $x_1^*x_2^*$ through
the cubic coefficient $\tau_\eta$, which stays away from zero as $\lambda_\eta\to0$ (compare Remark~\ref{rem:triple}).
As $\eta\to1$, by contrast, $\tau_\eta$ and $\lambda_\eta$ vanish at the same rate, and this example does not force
the deterioration. The theorem concerns polynomials of degree up to $n^\delta$; what it does and does not
suggest about other algorithms is discussed in Section~\ref{sec:scope}. The signed estimand $x_1^*$, which is
identifiable for $p_0>0$, is not covered (Conjecture~\ref{conj:signed}).

\subsection{What was known}

Above the KS threshold, Liu, Mohanty and Raghavendra~\cite{LMR2021} give a spectral algorithm for weak recovery in
a general class of planted factor models, in which each ordered triple of variables carries clauses independently;
for the planting~\eqref{eq:cdc} their threshold parameter is exactly $\kappa$ (Section~\ref{sec:known}), and we do not
transfer their result formally to the independent-slot model. Below the threshold, Kunisky~\cite{Kunisky2024} proves
that no sequence of functions of coordinate degree $O(n/\log n)$ strongly separates the planted model from random
3-SAT with uniform signs and the same clause density; for~\eqref{eq:cdc} his hypothesis is again $\kappa<1$
(Section~\ref{sec:known}). That is a statement about detection. Recovery can be harder than detection, and
low-degree evidence for it needs a different argument~\cite{SchrammWein2022}. Earlier rigorous algorithmic work on
this family operates at a coarser scale. Flaxman's spectral algorithm finds a satisfying assignment at linear density
above a non-explicit constant for every planting of this kind except exact 3-XOR~\cite[Theorem~1]{Flaxman2003}.
Feldman, Perkins and Vempala relate the number of clauses needed by statistical-query algorithms to the distribution
complexity $r$ of the planting, the smallest order of a nonzero Fourier coefficient~\cite[Theorems~1.2
and~1.3]{FPV2018}; here $r=2$, so their bounds live at the scale of $n$ clauses up to logarithmic factors and do not
resolve the constant $\alpha$.

For estimation, Sohn and Wein~\cite{SohnWein2025} developed a certificate method that gives sharp low-degree
lower bounds at the KS threshold for the stochastic block model~\cite[Theorem~2.8]{SohnWein2025}. Their proof
requires a connectivity matrix with positive entries, and they leave the case of zero entries open~\cite[Remark~2.9,
p.~20]{SohnWein2025}; Chin, Mossel, Sohn and Wein restate the problem, with planted coloring as the motivating
example~\cite[p.~6]{CMSW2025}. Satisfiable plantings have zero entries by construction: $Q(---)=0$ always, and
$Q(+++)=0$ when $p_0=0$. Zero entries are allowed in Kunisky's detection bounds for block models with interaction
matrices or tensors in $[0,1]$~\cite[Theorems~1.16 and~1.19]{Kunisky2024}, and in the low-degree lower bounds of Huang
and Mossel for reconstruction on trees below the KS threshold, first for degree logarithmic in the number of
leaves~\cite[Theorem~1.6]{HuangMossel2024} and then for polynomial degree with any ergodic channel~\cite[Theorem~1.5
and Remark~4.2]{HuangMossel2025}. Kothari, Vempala, Wein and Xu prove low-degree hardness of recovering a planted
coloring in the dense random graph $G(n,1/2)$~\cite{KVWX2023}, a recovery problem with zero entries. These results
concern testing, reconstruction of the root of a tree, or a dense graph; Theorem~\ref{thm:main} concerns recovery on
the sparse random hypergraph itself. To our knowledge, no low-degree lower bound for recovery in a sparse planted
hypergraph constraint satisfaction problem has appeared before, and Theorem~\ref{thm:main} answers the analogue of the
zero-entry question of~\cite[Remark~2.9]{SohnWein2025} for this hypergraph model.

\subsection{An information--computation gap}\label{sec:intro-gap}

Below the KS threshold, recovery can still be possible without computational constraints. Multiplying the three
literal signs of a clause gives a noisy parity of the three planted values, so the formula contains a sparse noisy
3-XOR system; this reduction is noted by Barthel et al.~\cite[p.~3]{Barthel2002}. The first-moment method for weak
recovery, as used by Gu and Pandey for hypergraph block models~\cite[Theorem~2]{GuPandey2024} (see~\cite[p.~3]{GuPandey2024}
for its earlier use in the stochastic block model), then applies. Let $\nu:=Q(t_1t_2t_3=-1)=(1-4p_0)/2$ be the parity
flip probability and $h(x)=-x\ln x-(1-x)\ln(1-x)$. For $y\in\{\pm1\}^n$ let $\mathrm{Viol}(y)$ be the number of clauses whose sign
vector $q$ on $S$ satisfies $\prod_{v\in S}q_vy_v=-1$.

\begin{theorem}[information-theoretic weak recovery]\label{thm:it}
Let $p_0\in[0,\frac14]$ and $\eta=0$. If $\alpha(\ln2-h(\nu))>\ln2$, then there is $\rho_0=\rho_0(p_0,\alpha)>0$ such
that, with probability tending to $1$ as $n\to\infty$, every minimizer $\hat x$ of $\mathrm{Viol}$ satisfies
$\langle\hat x,x^*\rangle\ge\rho_0n$.
\end{theorem}

Theorem~\ref{thm:it} recovers the sign as well, since $\mathrm{Viol}(-y)$ is the number of clauses minus $\mathrm{Viol}(y)$. Write
$\alpha_{\rm IT}^+(p_0):=\ln2/(\ln2-h(\nu))$; the superscript records that this is an upper bound on the
information-theoretic threshold for weak recovery. Theorems~\ref{thm:main} and~\ref{thm:it} give the following.

\begin{corollary}[low-degree gap]\label{cor:gap}
Let $\eta=0$, $p_0\in[0,\frac14)$ and $\alpha_{\rm IT}^+(p_0)<\alpha<\alpha_{\rm KS}(p_0)$. Then, with probability
$1-o(1)$, every minimizer $\hat x$ of $\mathrm{Viol}$ satisfies $\langle\hat x,x^*\rangle\ge\rho_0n$, while
$\Corr_{\le D}(x_1^*x_2^*)^2\le(1+C)/(n(1-\kappa))\to0$ for all $1\le D\le n^\delta$, with $\delta,C$ as in
Corollary~\ref{cor:below-ks}.
\end{corollary}

The inequality $\alpha^+_{\rm IT}(p_0)<\alpha_{\rm KS}(p_0)$ holds exactly for $p_0\in(p_*,\frac14)$; this is proved in
Section~\ref{sec:it} by monotonicity, and only the value $p_*\approx0.12121$ is numerical. The two curves cross at
$\alpha\approx5.652$. For instance, the window is $(3.596,9.375)$ at $p_0=0.15$ and $(1.883,37.5)$ at $p_0=0.2$. Take
$\alpha=4.3$, just above the satisfiability threshold $\alpha_c\approx4.25$ of uniform random 3-SAT, near which
benchmark instances are usually generated~\cite[p.~1]{Barthel2002}. There the window contains every
$p_0\in(0.1380,\frac14)$, while $\kappa>1$ holds only for $p_0<p_{\rm KS}(4.3)\approx0.1023$. Kunisky's result shows
that low coordinate-degree tests also fail to detect the planting throughout the window. The restriction $p_0<\frac14$
is essential: at $p_0=\frac14$ the planting is 3-XOR-SAT, which low-degree tests fail to detect at this density while
Gaussian elimination solves it, the standard example of a brittle algebraic algorithm~\cite[Section~6.4.2]{Wein2025};
there the failure of low-degree methods is not evidence of a computational gap.

\subsection{The technique}

The proof follows the certificate method of Sohn and Wein~\cite{SohnWein2025}: any solution $u$ of a triangular
linear system indexed by sets of clauses bounds $\Corr_{\le D}$ by $\|u\|$ (Lemma~\ref{lem:certificate}). Replacing each
clause's signs by its truth pattern $t_S=q_S\odot x^*_S$ turns the planted model into a product measure independent of
$x^*$, and estimating $x_1^*x_2^*$ into a projection in the sector of functions that transform like $x_1x_2$ under the
gauge group $\{\pm1\}^n$ (Proposition~\ref{prop:gauge}). We test against products, over clauses, of orthonormal
functions of a single clause; with these, the clause-presence variables factor out exactly (Lemma~\ref{lem:pi-removal}),
and the certificate reduces to a system for functions $g_B$ of the truth patterns on finite sets $B$ of three-sets,
called blocks. In these coordinates the system says that, for every block $B$, the sum of $g_C$ over the nonempty
sub-blocks $C\subseteq B$ equals the posterior mean of $x_1^*x_2^*$ given the signs on $B$ (Remark~\ref{rem:recursion}).
M\"obius inversion therefore solves it explicitly (Proposition~\ref{prop:mobius}):
\[
g_B=\sum_{C\subseteq B}(-1)^{|B\setminus C|}\,\E\bigl[x_1^*x_2^*\bigm|\text{signs on }C\bigr],\qquad
\|u_B\|^2\le\pi^{|B|}(1-\pi)^{-|B|}\,\E_{P_B}[g_B^2],
\]
where $P_B$ is the planted law of the signs on $B$. The block Gram matrices act as multiplication by the likelihood
ratio of the signs, which vanishes exactly on unsatisfiable sign patterns (Lemma~\ref{lem:spectrum}); for satisfiable
plantings they can be singular, but the closed form never inverts them, and this is how the zero entries are handled.
The increment $g_B$ vanishes unless $B$ is \emph{good}, which excludes, among others, blocks with a component avoiding
the variables $1$ and $2$ and blocks with a clause containing two variables, other than $1$ and $2$, that lie in no
other clause (Lemma~\ref{lem:good}).
The \emph{excess} $e(B)=2|B|+1-|V(B)|$, where $V(B)$ is the set of variables of $B$, counts the independent cycles of a
connected block. For a good block the M\"obius sum collapses to a mixed finite difference over at most $5e+1$
\emph{pieces}, namely the maximal chains of clauses between branch points and the clauses at which chains branch
(Lemma~\ref{lem:pieces}). Writing the posterior mean as a ratio of two polynomials in variables attached to the pieces
and extending holomorphically in the long chains of clauses, a Cauchy estimate on a polydisc gives
$|g_B|\le A(e)|\lambda_\eta|^{|B|}$ (Theorem~\ref{thm:analytic}). The loss $A(e)$ grows factorially in $e$, and for this
certificate such growth is unavoidable (Remark~\ref{rem:fat-theta}), but it is harmless: each unit of excess costs a
factor $n^{-1}$ in the number of embeddings and gains only a factor polynomial in $D$, so the sum over blocks converges
for $D\le n^\delta$ (Section~\ref{sec:proof}).

\paragraph{Relation to earlier methods.} The gauge-latent reformulation combines the classical gauge of planted
satisfiability, under which the planted assignment may be taken to be all true~\cite[p.~2]{Barthel2002}, with the
expansion of Sohn and Wein in the underlying independent variables~\cite[Section~1.2.1]{SohnWein2025}. Its use is
that the vertex labels disappear: in the argument of Sohn and Wein, positivity of the connectivity matrix enters through
a lower bound on a variance mass taken over vertex labels~\cite[Lemma~6.13]{SohnWein2025}, whereas here the zero entries
resurface only as singular block Gram matrices. The identity behind the closed form is the inclusion--exclusion on
subsets that underlies orthogonal decompositions of Efron--Stein type~\cite{EfronStein1981}; Kunisky uses it, for
instance, to decompose a likelihood ratio under a product null~\cite[eq.~(26)]{KuniskyLCD1}. Sohn and Wein note that
they do not have a closed-form expression for $M^+$, which would give the minimum-norm solution~\cite[p.~9]{SohnWein2025},
and they construct their solution recursively. For the stochastic block model they bound the analogues of the
increments by an induction on the excess that conditions on vertex labels, with a loss exponential in the
excess~\cite[Proposition~6.9]{SohnWein2025}. That induction has no direct analogue for three-body clauses with hard
constraints, and the analytic bound replaces it, at the price of a loss that is factorial rather than exponential. As
far as we are aware, the use of inclusion--exclusion as a closed form for the block certificate, the treatment of zero
entries through it, and the polydisc bound are new in this context. The information-theoretic side
(Section~\ref{sec:it}) combines the published reduction and method above.

\paragraph{Organization.} Section~\ref{sec:model} sets up the model and the low-degree framework, and
Section~\ref{sec:gauge} introduces gauge-latent coordinates. Section~\ref{sec:certificate} presents the certificate
and Section~\ref{sec:mobius} its M\"obius closed form. Section~\ref{sec:blocks} describes the block structure and the
counting, and Section~\ref{sec:analytic} proves the analytic bound. Section~\ref{sec:proof} assembles the proof of
Theorem~\ref{thm:main}. Section~\ref{sec:it} treats the information-theoretic side and the gap, and
Section~\ref{sec:discussion} closes with open problems.

%% file: sec-model.tex
\section{The model and the low-degree framework}\label{sec:model}

\subsection{Planted 3-SAT with independent slots}

Let $n\ge3$ and let $\Slots=\binom{[n]}3$ be the set of three-element subsets of $[n]$, which we call \emph{slots}. For
$\sigma\in\{\pm1\}^n$ and $S\in\Slots$ write $\sigma_S\in\{\pm1\}^S$ for the restriction, and $\odot$ for the
coordinatewise product. A law $Q$ on $\{\pm1\}^3$ is \emph{exchangeable} if it is invariant under permutations of the
coordinates; it then defines a law on $\{\pm1\}^S$ for every $S\in\Slots$, which we also call $Q$.

\begin{definition}[planted and null models]\label{def:model}
Fix an exchangeable law $Q$ on $\{\pm1\}^3$, a density $\alpha>0$, and put $\pi=\pi_n:=\alpha n/\binom n3$, assumed
to be at most $1$.
\begin{itemize}
\item Under the \emph{planted law} $\Pp=\Pp_{n,\alpha,Q}$, draw $x^*$ uniformly from $\{\pm1\}^n$. Independently for each
  slot $S$, draw $h_S\sim{\rm Ber}(\pi)$ and, when $h_S=1$, a sign vector $q_S\in\{\pm1\}^S$ with
  $\Pp(q_S=q\mid x^*)=Q(q\odot x^*_S)$, independently over slots. The observation on $S$ is $Y_S=\star$ if $h_S=0$
  and $Y_S=q_S$ if $h_S=1$, and the instance is $Y=(Y_S)_{S\in\Slots}$.
\item Under the \emph{null law}, the $h_S$ are as above and each $q_S$ is uniform on $\{\pm1\}^S$, independently of
  everything else.
\end{itemize}
The pair $(S,q_S)$ with $h_S=1$ is read as the clause $\bigvee_{v\in S}\ell_v$, where $\ell_v$ is the literal $x_v$ if
$q_{S,v}=+1$ and $\neg x_v$ if $q_{S,v}=-1$. Its \emph{truth pattern} is $t_S:=q_S\odot x^*_S$, so that $t_{S,v}=+1$
exactly when $\ell_v$ is true under $x^*$. If $Q(---)=0$, then $x^*$ satisfies every clause.
\end{definition}

The number of clauses $M=\sum_Sh_S$ is binomial with mean $\alpha n$. The CDC planting is the law~\eqref{eq:cdc}, and
for $\eta\in[0,1]$ its \emph{$\eta$-resampled} version is
\[
Q_\eta:=(1-\eta)Q+\eta\,{\rm Unif}(\{\pm1\}^3),
\]
which amounts to replacing the signs of each clause, independently with probability $\eta$, by uniform signs. We
write $\Pp_{n,\alpha,p_0,\eta}$ for the planted law with $Q_\eta$ in place of $Q$; the null law does not depend on
$(p_0,\eta)$.

\paragraph{Fourier coefficients.} For $U\subseteq S$ let $\chi_U(t)=\prod_{v\in U}t_v$, and let
$\hc_U:=\E_{Q_\eta}\chi_U$. By exchangeability $\hc_U$ depends only on $|U|$. For the CDC planting a direct count gives
\begin{equation}\label{eq:fourier}
\hc_U=\begin{cases}1,&|U|=0,\\0,&|U|=1,\\ \lambda_\eta=(1-\eta)\frac{4p_0-1}3,&|U|=2,\\ \tau_\eta=(1-\eta)\,4p_0,&|U|=3,\end{cases}
\qquad
8Q_\eta(t)=\sum_{U\subseteq[3]}\hc_U\chi_U(t).
\end{equation}
For instance, $\E_Qt_1=p_0+\frac{1-4p_0}6-\frac{1+2p_0}6=0$, since $t_1=+1$ in two of the three patterns with one
$-1$ and in one of the three patterns with two $-1$. The vanishing of the first-order coefficients is the zero-field
condition. Put
\[
\kappa_\eta:=6\alpha\lambda_\eta^2,\qquad \nu:=Q(t_1t_2t_3=-1)=\tfrac{1-4p_0}2 ,
\]
the latter being the parity flip probability of the exact planting. When $\eta$ is fixed we write $\lambda=\lambda_\eta$,
$\tau=\tau_\eta$ and $\kappa=\kappa_\eta$. For $\eta=0$ we have $\tau=1-2\nu$ and $\kappa=6\alpha\lambda^2=\frac83\alpha\nu^2$.

\subsection{Exchangeable satisfiable plantings}

The next lemma explains why the CDC family is the natural zero-field object.

\needspace{11\baselineskip}
\begin{lemma}[classification]\label{lem:classification}
Let $Q$ be an exchangeable law on $\{\pm1\}^3$ with $Q(---)=0$, and write $Q(t)=w_j$ when $t$ has exactly $j$ entries
equal to $+1$, so that $w_0=0$ and $w_3+3w_2+3w_1=1$. Then $\E_Qt_k=w_3+w_2-w_1$ and $\E_Qt_kt_l=w_3-w_2-w_1$ for
$k\ne l$. If $\E_Qt_k=0$, then $\E_Qt_kt_l=-2w_2\le0$, with equality if and only if $Q$ is uniform on the four
even-parity patterns. Consequently every such $Q$ falls into exactly one of three classes:
\begin{enumerate}
\item nonzero field, $\E_Qt_k\ne0$;
\item zero field with $\E_Qt_kt_l<0$: this is the CDC law~\eqref{eq:cdc} with $p_0=w_3\in[0,\frac14)$;
\item planted 3-XOR-SAT, the CDC law with $p_0=\frac14$.
\end{enumerate}
\end{lemma}

\begin{proof}
The coordinate $t_k$ equals $+1$ in the pattern $+++$, in two of the three patterns with two entries $+1$, and in one
of the three patterns with one entry $+1$; this gives $\E t_k=w_3+(2-1)w_2+(1-2)w_1$. The product $t_kt_l$ equals $+1$
in $+++$, in one of the three patterns with two entries $+1$ (the one whose $-1$ is the third coordinate), and in one
of the three patterns with one entry $+1$ (the one whose $+1$ is the third coordinate); this gives
$\E t_kt_l=w_3-w_2-w_1$. Zero field means $w_1=w_3+w_2$, hence $\E t_kt_l=-2w_2$. If $w_2=0$, then $w_1=w_3$ and
$4w_1=1$, which is the uniform law on $\{+++\}$ and the three patterns with one $+1$, that is, on the patterns with
$t_1t_2t_3=+1$. Finally, with $p_0=w_3$ and $w_2\ge0$, zero field and normalization give $w_2=(1-4p_0)/6$ and
$w_1=(1+2p_0)/6$, which is~\eqref{eq:cdc}, and $w_2\ge0$ forces $p_0\le\frac14$.
\end{proof}

In class 1 the literal sign $q_{S,v}$ is correlated with $x^*_v$, so the signs themselves are informative at degree
one. Class 3 is a linear system over $\mathbb F_2$ satisfied by $x^*$. Our results concern class 2 and its
$\eta$-resampled versions.

\subsection{Low-degree estimation}

Each slot is one coordinate, taking values in the nine-element set $\{\star\}\cup\{\pm1\}^S$. Let $V_{\le D}$ be the
linear span of the functions of $Y$ that depend on at most $D$ coordinates; we say that its elements have
\emph{coordinate degree} at most $D$. Every polynomial of degree at most $D$ in the indicators
$\1\{Y_S=\omega\}$, or in the variables $h_S$ and $h_Sq_{S,v}$, lies in $V_{\le D}$. For a square-integrable estimand
$x$, define
\[
\Corr_{\le D}(x):=\sup_{f\in V_{\le D},\ f\ne0}\frac{\E_\Pp[f(Y)x]}{\sqrt{\E_\Pp[f(Y)^2]\,\E[x^2]}},\qquad
\MMSE_{\le D}(x):=\inf_{f\in V_{\le D}}\E_\Pp[(f(Y)-x)^2].
\]
Since $V_{\le D}$ is a linear space containing the constants, orthogonal projection onto it gives
$\MMSE_{\le D}=(1-\Corr_{\le D}^2)\E[x^2]$, as recorded in~\cite[Fact~1.2]{SohnWein2025} after~\cite{SchrammWein2022}. We use
the estimand $x=x_1^*x_2^*$, for which $\E[x^2]=1$ and $\MMSE_{\le0}=1$. Bounding the correlation over coordinate
degree is stronger than bounding it over polynomial degree in any of the encodings above.

The planted law is invariant under relabelling the variables, and relabelling maps $V_{\le D}$ to itself. Hence
$\Corr_{\le D}(x_a^*x_b^*)$ is the same for all pairs $a\ne b$, and the average over pairs of the degree-$D$ errors
for estimating the matrix $(x_a^*x_b^*)_{a\ne b}$ entrywise equals $\MMSE_{\le D}(x_1^*x_2^*)$; compare the
corresponding remark in~\cite[Section~2.2]{SohnWein2025}.

\subsection{The Kesten--Stigum threshold in earlier work}\label{sec:known}

We record how two known results specialize to the CDC planting; in both cases the threshold is $\kappa_\eta=1$.

\paragraph{Weak recovery above the threshold.} Liu, Mohanty and Raghavendra~\cite{LMR2021} consider planted models
in which each ordered tuple of distinct variables carries a factor of a given type independently with probability
proportional to $n^{-(a-1)}$ times a nonnegative weight of the planted colours~\cite[Definition~2.1]{LMR2021}. Planted
3-SAT with clause law $Q_\eta$ is the case of two colours with uniform prior, arity $a=3$, and eight factor types
$\phi_s(c)=\alpha\,Q_\eta(s\odot c)$, $s\in\{\pm1\}^3$, each ordered triple carrying a type-$s$ factor independently with
probability $\phi_s(x^*)/n^2$; the expected number of clauses is $(1+o(1))\alpha n$ and the truth patterns have law
$Q_\eta$. Zeros of the weights are allowed; they occur when $\eta=0$. Because $Q_\eta$ has zero field, the trivial messages form a fixed point of belief
propagation, and the conditional law of the colour at one position given the colour at another, under the factor
law $\propto\phi_s$, is $\frac12J+\frac12s_as_b\lambda_\eta\,ee^\top$ with $e=(1,-1)^\top$ and $J$ the all-ones matrix.
The centred transfer matrices of~\cite[Section~2.6]{LMR2021} are therefore $\frac12s_as_b\lambda_\eta\,ee^\top$, and
summing over the eight types and the six ordered pairs of distinct positions shows that their operator
$\mathcal L$~\cite[Section~4]{LMR2021} has rank one, with eigenvalue $6\alpha\lambda_\eta^2=\kappa_\eta$. Their growth rates
$\alpha_\ell$ (their notation, unrelated to the density $\alpha$) satisfy
\[
\lim_{\ell\to\infty}\alpha_\ell^{1/(2\ell)}=\sqrt{\kappa_\eta},
\]
so~\cite[Theorems~2.10 and~8.1]{LMR2021} give a polynomial-time spectral algorithm that outputs a bounded list of unit vectors, one of which satisfies $|\langle u,x^*\rangle|=\Omega(\sqrt n)$,
whenever $\kappa_\eta>1$. This is a statement for their independent-inclusion model over ordered
triples; we do not transfer it formally to Definition~\ref{def:model}.

\paragraph{No low-degree detection below the threshold.} Kunisky~\cite{Kunisky2024} studies generalized stochastic
block models~\cite[Definition~1.1]{Kunisky2024}. Definition~\ref{def:model} with $Q_\eta$ is such a model with $p=3$,
$k=2$ labels, observation space $\{\star\}\cup\{\pm1\}^3$ (signs attached to the sorted elements of $S$) and channels
$\mu_a(\star)=1-\pi$, $\mu_a(s)=\pi Q_\eta(s\odot a)$ for $a\in\{\pm1\}^3$; his null model is our null law. The channel
average is $\mu_{\rm avg}(s)=\pi/8$ for every $Q$, and the model is non-trivial, regular and weakly symmetric in the
sense of~\cite[Assumption~1.2]{Kunisky2024}. By Parseval, $\sum_tQ_\eta(t)Q_\eta(t\odot c)=\frac18\sum_U\hc_U^2\chi_U(c)$,
and the characteristic tensor of~\cite[Definition~1.7]{Kunisky2024} is
\[
T_{(a_1,b_1),(a_2,b_2),(a_3,b_3)}=\frac\pi6\Bigl[\lambda_\eta^2(c_1c_2+c_1c_3+c_2c_3)+\tau_\eta^2c_1c_2c_3\Bigr],\qquad c_i=a_ib_i .
\]
Its marginalizations~\cite[Definition~1.9]{Kunisky2024} are $T^{(1)}=0$ and $T^{(2)}=\frac\pi6\lambda_\eta^2\,ww^\top$,
where $w_{(a,b)}=ab$ on $\{\pm1\}^2$, so that $\|T^{(2)}\|=\frac{2\pi}3\lambda_\eta^2$; and $\|T^{(3)}\|_{\rm inj}\le\|T\|_F=O(n^{-2})$.
The hypothesis of~\cite[Theorem~1.14]{Kunisky2024},
\[
\|T^{(2)}\|\le(1-\eps)\,\frac{k^2}{p(p-1)}\,n^{-(p-1)}=(1-\eps)\,\frac23\,n^{-2},
\]
reads $n^2\pi\lambda_\eta^2\le1-\eps$. Since $n^2\pi\to6\alpha$, it holds for all large $n$ and some $\eps>0$ exactly
when $\kappa_\eta<1$. In that case no sequence of functions of coordinate degree $O(n/\log n)$ strongly separates the
planted law from the null law~\cite[Definition~1.5 and Theorem~1.14]{Kunisky2024}. (Alternatively, the factor
$(1-\eta)^2$ comes from Kunisky's resampling theorem~\cite[Theorem~1.26]{Kunisky2024}.) The critical line
$\kappa_\eta=1$ is covered by neither result.

%% file: sec-gauge.tex
\section{Gauge-latent coordinates}\label{sec:gauge}

The instance $Y$ depends on $x^*$ through every clause, so its coordinates are dependent under $\Pp$. In this section
we pass to latent variables that form a product measure independent of $x^*$, in which the estimation problem becomes a
projection in one symmetry sector. The reformulation combines two known ingredients: the gauge of planted
satisfiability, under which one may restrict to formulas satisfied by the all-true assignment~\cite[p.~2]{Barthel2002},
and the approach of Sohn and Wein, who work with functions of the underlying independent random variables from which
the data are generated~\cite[Section~1.2.1]{SohnWein2025}.

\paragraph{Features.} For a slot $S$ put $\varphi_{S,\emptyset}(Y_S):=h_S-\pi$ and
$\varphi_{S,U}(Y_S):=h_S\chi_U(q_S)$ for $\emptyset\ne U\subseteq S$. Under the null law these eight functions and
the constant $1$ are orthogonal, with $\E\varphi_{S,U}^2=\pi$ for $U\ne\emptyset$ and $\E\varphi_{S,\emptyset}^2=\pi(1-\pi)$,
so they form a basis of the functions of $Y_S$. A \emph{feature assignment} $\gamma$ is a finite set
$\supp\gamma\subseteq\Slots$ together with a subset $U_S\subseteq S$ for each $S\in\supp\gamma$; the value
$U_S=\emptyset$ is allowed and stands for the presence feature. Write $|\gamma|:=|\supp\gamma|$, define the
\emph{boundary} $\partial\gamma:=\triangle_{S\in\supp\gamma}U_S\subseteq[n]$ (symmetric difference), and put
$\varphi_\gamma:=\prod_{S\in\supp\gamma}\varphi_{S,U_S}$. Expanding a function of at most $D$ coordinates in the product
basis shows that $\{\varphi_\gamma:|\gamma|\le D\}$ spans $V_{\le D}$.

\paragraph{Latent variables.} Under $\Pp$, put $t_S:=q_S\odot x^*_S$ when $h_S=1$, and let $t_S$ be an independent
draw from $Q_\eta$ when $h_S=0$. Let $W:=(h_S,t_S)_{S\in\Slots}$ and
$\mathcal W:=({\rm Ber}(\pi)\otimes Q_\eta)^{\otimes\Slots}$.

\begin{lemma}\label{lem:latent}
Under $\Pp$, the latent vector $W$ has law $\mathcal W$ and is independent of $x^*$. Moreover, for every feature
assignment $\gamma$,
\begin{equation}\label{eq:gauge}
\varphi_\gamma(Y)=\Phi_\gamma(W)\,x^{*\partial\gamma},\qquad
\Phi_\gamma(W):=\prod_{S\in\supp\gamma}\phi_{U_S}(h_S,t_S),
\end{equation}
where $\phi_\emptyset(h,t)=h-\pi$, $\phi_U(h,t)=h\chi_U(t)$ for $U\ne\emptyset$, and $x^{*B}:=\prod_{v\in B}x^*_v$.
\end{lemma}

\begin{proof}
Given $x^*$, the map $q\mapsto q\odot x^*_S$ is a bijection of $\{\pm1\}^S$ carrying the conditional law of $q_S$ to
$Q_\eta$. Hence, conditionally on $x^*$, the pairs $(h_S,t_S)$ are independent with law ${\rm Ber}(\pi)\otimes Q_\eta$,
which does not depend on $x^*$. For~\eqref{eq:gauge}, $q_{S,v}=t_{S,v}x^*_v$ gives
$h_S\chi_U(q_S)=h_S\chi_U(t_S)x^{*U}$, and the factors $x^{*U_S}$ multiply to $x^{*\partial\gamma}$ because
$(x_v^*)^2=1$.
\end{proof}

The variables $t_S$ are the truth patterns of the clauses. The group $\{\pm1\}^n$ acts on instances by
$q_S\mapsto q_S\odot\sigma_S$, and~\eqref{eq:gauge} says that $\varphi_\gamma$ transforms with the character
$\sigma^{\partial\gamma}$. The estimand $x_1^*x_2^*$ selects the sector $\partial\gamma=\{1,2\}$.

\begin{proposition}[gauge sector]\label{prop:gauge}
Let $\Ff_{12}^{\le D}:=\mathrm{span}\{\Phi_\gamma:|\gamma|\le D,\ \partial\gamma=\{1,2\}\}\subseteq L^2(\mathcal W)$. Then
\[
\Corr_{\le D}(x_1^*x_2^*)^2=\sup_{F\in\Ff_{12}^{\le D},\,F\ne0}\frac{(\E_{\mathcal W}F)^2}{\E_{\mathcal W}F^2}
=\bigl\|\mathrm{proj}_{\Ff_{12}^{\le D}}1\bigr\|^2_{L^2(\mathcal W)} .
\]
\end{proposition}

\begin{proof}
Write $f\in V_{\le D}$ as $\sum_\gamma\hat f_\gamma\varphi_\gamma$ with $|\gamma|\le D$. By~\eqref{eq:gauge},
$f=\sum_{B\subseteq[n]}x^{*B}F_B(W)$ with $F_B=\sum_{\partial\gamma=B}\hat f_\gamma\Phi_\gamma$. Since $x^*$ is uniform
and independent of $W$, $\E[x^{*B}x^{*B'}]=\1\{B=B'\}$, so
$\E_\Pp[fx_1^*x_2^*]=\E_{\mathcal W}F_{\{1,2\}}$ and $\E_\Pp f^2=\sum_B\E_{\mathcal W}F_B^2\ge\E_{\mathcal W}F_{\{1,2\}}^2$.
This proves the inequality $\le$. For $\ge$, take $\hat f_\gamma=0$ unless $\partial\gamma=\{1,2\}$. The last equality
is the variational description of the projection of $1$.
\end{proof}

Proposition~\ref{prop:gauge} uses only the form $Q_\eta(q\odot x^*_S)$ of the clause law, not zero field. The
functions $\Phi_\gamma$ need not be linearly independent; for $\eta=0$ they satisfy relations coming from the zeros of
$Q$, and this is harmless for the certificate below.

\paragraph{Linear paths and the null normalization.} The leading term in Theorem~\ref{thm:main} comes from chains of
clauses joining $1$ to $2$. If the planted second moment in the definition of $\Corr_{\le D}$ is replaced by the null
second moment, the resulting quantity is explicit, and these chains again give its main part (Remark~\ref{rem:null}). A \emph{linear path of length} $t\ge1$ is a set of slots
$\{S_1,\dots,S_t\}$ with $S_i=\{v_{i-1},v_i,w_i\}$, where $v_0=1$, $v_t=2$, and the $2t+1$ variables
$v_0,\dots,v_t,w_1,\dots,w_t$ are distinct.

\begin{proposition}[path count]\label{prop:null}
Let $p_0\in[0,\frac14]$ and $\eta\in[0,1]$. The number of linear paths of length $t$ is $N_t:=(n-2)_{t-1}(n-t-1)_t$,
where $(m)_k=m(m-1)\cdots(m-k+1)$, and for $2t\le n$
\[
\frac{\kappa_\eta^t}n\Bigl(1-\frac{4t^2}n\Bigr)\le N_t\,\pi^t\lambda_\eta^{2t}\le\frac{\kappa_\eta^t}{n-1}.
\]
\end{proposition}

\begin{proof}
A linear path is determined by the ordered sequence $(v_1,\dots,v_{t-1})$ of distinct elements of
$[n]\setminus\{1,2\}$ and the sequence $(w_1,\dots,w_t)$ of distinct elements outside $\{v_0,\dots,v_t\}$, which gives
$N_t$. With $\pi=6\alpha/((n-1)(n-2))$ we have $\pi\lambda_\eta^2=\kappa_\eta/((n-1)(n-2))$. The upper bound follows
from $N_t\le(n-2)^{2t-1}$. For the lower bound, $N_t\ge(n-2t)^{2t-1}$, so
$N_t\pi^t\lambda_\eta^{2t}\ge\kappa_\eta^t(n-2t)^{2t-1}/n^{2t}\ge\frac{\kappa_\eta^t}n(1-\frac{2t}n)^{2t-1}$, and Bernoulli's
inequality finishes the proof.
\end{proof}

\begin{remark}[the null-normalized correlation]\label{rem:null}
Let $I^+:=\{\gamma:\partial\gamma=\{1,2\},\ |U_S|\in\{2,3\}\text{ for all }S\in\supp\gamma\}$. Then
\[
\sup_{f\in V_{\le D},\,f\ne0}\frac{\E_\Pp[fx_1^*x_2^*]^2}{\E_{\rm null}f^2}=\sum_{\gamma\in I^+,\ |\gamma|\le D}\pi^{|\gamma|}\prod_{S\in\supp\gamma}\hc_{U_S}^2 .
\]
Indeed, under the null law the $\varphi_\gamma$ are orthogonal: if $\gamma\ne\gamma'$, some slot carries different
factors, or a factor against the constant, and $\E_{\rm null}\varphi_{S,U}=0$. Their norms are
$\E_{\rm null}\varphi_\gamma^2=\prod_S\pi(1-\pi\1\{U_S=\emptyset\})$. Under $\Pp$, Lemma~\ref{lem:latent} gives
$\E_\Pp[\varphi_\gamma x_1^*x_2^*]=\1\{\partial\gamma=\{1,2\}\}\prod_S\E\phi_{U_S}(h_S,t_S)$, with
$\E\phi_\emptyset=0$ and $\E\phi_U=\pi\hc_U$. Since $\hc_U=0$ for $|U|=1$, only $\gamma\in I^+$ contribute, each with
$c_\gamma=\pi^{|\gamma|}\prod\hc_{U_S}$ and null norm $\pi^{|\gamma|}$, and Cauchy--Schwarz in the orthogonal expansion gives
the supremum $\sum c_\gamma^2/\pi^{|\gamma|}$. The path assignment of a linear path, $U_{S_i}=\{v_{i-1},v_i\}$, lies in
$I^+$ and contributes $\pi^t\lambda_\eta^{2t}$. By Proposition~\ref{prop:null}, the null-normalized correlation is
therefore at least the path sum $\frac1n\sum_{t\le D}\kappa_\eta^t(1-4t^2/n)$ when $2D\le n$, and Theorem~\ref{thm:main} says that the
planted-normalized correlation is at most this path sum times $1+O(D^C/n)$. The difficulty is that the two
normalizations are not comparable in general; see Remark~\ref{rem:N1}.
\end{remark}

%% file: sec-certificate.tex
\section{The certificate}\label{sec:certificate}

Proposition~\ref{prop:gauge} reduces Theorem~\ref{thm:main} to bounding the projection of $1$ onto
$\Ff_{12}^{\le D}$ in $L^2(\mathcal W)$. The difficulty is the denominator $\E_{\mathcal W}F^2$: the $\Phi_\gamma$ are
far from orthogonal. Sohn and Wein~\cite{SohnWein2025} bound such projections from above by exhibiting a solution of a
linear system; we state and prove the version we need. In Sections~\ref{sec:certificate}--\ref{sec:proof} we assume
throughout that $p_0\in[0,\frac14)$ and $\eta\in[0,1)$, so that $\lambda_\eta\ne0$.

\begin{lemma}[certificate~{\cite[Proposition~1.3]{SohnWein2025}}]\label{lem:certificate}
Let $(\Omega,\mu)$ be a probability space, $\{\Phi_\gamma\}_{\gamma\in I}$ a finite family in $L^2(\mu)$, and
$\{\Psi_j\}_{j\in J}$ a finite orthonormal family in $L^2(\mu)$. Put $c_\gamma:=\E_\mu\Phi_\gamma$ and
$M_{j\gamma}:=\E_\mu[\Phi_\gamma\Psi_j]$. If $u\in\R^J$ satisfies $\sum_ju_jM_{j\gamma}=c_\gamma$ for all $\gamma\in I$,
then every nonzero $F\in\mathrm{span}\{\Phi_\gamma\}$ satisfies $(\E_\mu F)^2\le\|u\|^2\,\E_\mu F^2$.
\end{lemma}

\begin{proof}
Write $F=\sum_\gamma\hat f_\gamma\Phi_\gamma$. Then $\E_\mu F=\sum_\gamma c_\gamma\hat f_\gamma=\sum_ju_j(M\hat f)_j\le\|u\|\,\|M\hat f\|$
by Cauchy--Schwarz, and $\|M\hat f\|^2=\sum_j(\E_\mu[F\Psi_j])^2\le\E_\mu F^2$ by Bessel's inequality.
\end{proof}

No orthogonality or linear independence of the $\Phi_\gamma$ is needed, and the $\Psi_j$ need not span. We apply the
lemma with $\mu=\mathcal W$, $I=\{\gamma:|\gamma|\le D,\ \partial\gamma=\{1,2\}\}$, and a product family.

\paragraph{A product orthonormal family.} Let $r:=|\supp Q_\eta|-1$, which is $7$ for $\eta>0$, $6$ for $\eta=0<p_0$
and $5$ for $\eta=p_0=0$. Fix an orthonormal basis $\psi_1,\dots,\psi_r$ of $L^2(Q_\eta)\ominus\R$ and put $\psi_0:=1$.
On one slot define
\[
e_0(h,t):=\frac{h-\pi}{\sqrt{\pi(1-\pi)}},\qquad e_\ell(h,t):=\frac{h\,\psi_\ell(t)}{\sqrt\pi}\quad(1\le\ell\le r).
\]
These are orthonormal in $L^2({\rm Ber}(\pi)\otimes Q_\eta)$ and orthogonal to the constants. For a nonempty finite set
$\beta\subseteq\Slots$ and $\ell\in\{0,\dots,r\}^\beta$ let $\Psi_{\beta,\ell}:=\prod_{S\in\beta}e_{\ell_S}(h_S,t_S)$; these form
an orthonormal family in $L^2(\mathcal W)$. Put $c'(\emptyset):=0$ and $c'(U):=\hc_U$ for $U\ne\emptyset$, and
$b^\pi(U,\ell):=\E[\phi_U e_\ell]$. Independence across slots and $\E e_\ell=0$ give
\begin{equation}\label{eq:M}
c_\gamma=\pi^{|\gamma|}\prod_{S\in\supp\gamma}c'(U_S),\qquad
M_{(\beta,\ell),\gamma}=\1\{\beta\subseteq\supp\gamma\}\prod_{S\in\supp\gamma\setminus\beta}\pi c'(U_S)\prod_{S\in\beta}b^\pi(U_S,\ell_S).
\end{equation}
A direct computation gives $b^\pi(U,\ell)=\sqrt\pi\,\E_{Q_\eta}[\chi_U\psi_\ell]$ for $\ell\ge1$ (including $U=\emptyset$,
where both sides vanish) and $b^\pi(U,0)=\sqrt{\pi(1-\pi)}\,\hc_U$. Thus
\begin{equation}\label{eq:b-scaling}
b^\pi(U,\cdot)=\sqrt\pi\,\Upsilon_1\,b^0(U,\cdot),\qquad b^0(U,\ell):=\E_{Q_\eta}[\chi_U\psi_\ell],\qquad \Upsilon_1:={\rm diag}(\sqrt{1-\pi},1,\dots,1),
\end{equation}
where $b^0(U,0)=\hc_U$.

\paragraph{The normalized system.} A \emph{block} is a finite set $B\subseteq\Slots$; write $V(B):=\bigcup_{S\in B}S$ and
$t_B:=(t_S)_{S\in B}$. For a feature assignment $\gamma$ and $\beta\subseteq\supp\gamma$ let
$\chi_{\gamma|\beta}(t_\beta):=\prod_{S\in\beta}\chi_{U_S}(t_S)$, with $\chi_\emptyset=1$.

\begin{definition}[normalized certificate]\label{def:normalized}
A \emph{normalized certificate} of degree $D$ is a family $(g_\beta)$, indexed by nonempty blocks $\beta$ with
$|\beta|\le D$, of functions $g_\beta\in L^2(Q_\eta^{\otimes\beta})$ of $t_\beta$, such that for every feature assignment
$\gamma$ with $|\gamma|\le D$ and $\partial\gamma=\{1,2\}$,
\begin{equation}\label{eq:normalized}
\sum_{\emptyset\ne\beta\subseteq\supp\gamma}\ \prod_{S\in\supp\gamma\setminus\beta}c'(U_S)\ \E_{Q_\eta^{\otimes\beta}}\bigl[g_\beta\,\chi_{\gamma|\beta}\bigr]
=\prod_{S\in\supp\gamma}c'(U_S).
\end{equation}
\end{definition}

The system~\eqref{eq:normalized} is triangular: the equation for $\gamma$ involves only $g_\beta$ with
$\beta\subseteq\supp\gamma$. It does not involve $\pi$. The next lemma shows that the presence variables cost only a
factor $\pi^{|\beta|}(1-\pi)^{-|\beta|}$ per block.

\begin{lemma}[removal of the presence variables]\label{lem:pi-removal}
If $(g_\beta)$ is a normalized certificate of degree $D$, then
\[
\Corr_{\le D}(x_1^*x_2^*)^2\le\sum_{1\le|\beta|\le D}\pi^{|\beta|}(1-\pi)^{-|\beta|}\,\E_{Q_\eta^{\otimes\beta}}\bigl[g_\beta^2\bigr].
\]
\end{lemma}

\begin{proof}
The products $\prod_{S\in\beta}\psi_{\ell_S}(t_S)$, $\ell\in\{0,\dots,r\}^\beta$, form an orthonormal basis of
$L^2(Q_\eta^{\otimes\beta})$, since $\{\psi_0,\dots,\psi_r\}$ is an orthonormal basis of $L^2(Q_\eta)$. Let $u^0_\beta$ be the
coefficient vector of $g_\beta$ in this basis, so $\|u^0_\beta\|^2=\E[g_\beta^2]$. The coefficient vector of
$\chi_{\gamma|\beta}$ is $a^0_{\gamma|\beta}:=\bigotimes_{S\in\beta}b^0(U_S,\cdot)$, hence
$\E[g_\beta\chi_{\gamma|\beta}]=\langle u^0_\beta,a^0_{\gamma|\beta}\rangle$. Put $\Upsilon_\beta:=\Upsilon_1^{\otimes\beta}$ and
$u_\beta:=\pi^{|\beta|/2}\Upsilon_\beta^{-1}u^0_\beta$. By~\eqref{eq:b-scaling}, $\bigotimes_{S\in\beta}b^\pi(U_S,\cdot)=\pi^{|\beta|/2}\Upsilon_\beta\,a^0_{\gamma|\beta}$, so
\[
\sum_{\beta,\ell}u_{\beta,\ell}M_{(\beta,\ell),\gamma}=\sum_{\emptyset\ne\beta\subseteq\supp\gamma}\pi^{|\gamma|-|\beta|}\prod_{S\notin\beta}c'(U_S)\;\pi^{|\beta|}\langle u^0_\beta,a^0_{\gamma|\beta}\rangle
=\pi^{|\gamma|}\prod_{S\in\supp\gamma}c'(U_S)=c_\gamma
\]
by~\eqref{eq:M} and~\eqref{eq:normalized}. Lemma~\ref{lem:certificate} and Proposition~\ref{prop:gauge} give
$\Corr_{\le D}^2\le\sum_\beta\|u_\beta\|^2$, and $\|\Upsilon_\beta^{-1}\|\le(1-\pi)^{-|\beta|/2}$.
\end{proof}

Sohn and Wein construct their solution recursively over graphs, solving for one group of unknowns at a
time~\cite[Section~6.3]{SohnWein2025}. In the present setting several feature assignments share the same set of
slots, so the natural analogue processes all unknowns of a block $\beta$ at once, through the Gram matrix of the
vectors $a^0_{\gamma|\beta}$. Such a step is solvable only if its data lie in the range of that matrix, which for
$\eta=0$ can be singular (Lemma~\ref{lem:spectrum}). The next section avoids the question by writing down an explicit
normalized certificate.

%% file: sec-mobius.tex
\section{The M\"obius closed form}\label{sec:mobius}

This section contains the decisive step: an explicit normalized certificate, built from posterior means on
sub-blocks. We first rewrite the system~\eqref{eq:normalized} in terms of functions of truth patterns.

\paragraph{Notation.} For a block $B$ let $T_B:=\prod_{S\in B}\{\pm1\}^S$ carry the uniform measure, written
$\E_{\rm u}$. For $S\in B$ and $t\in T_B$ put $\rho_S(t):=8Q_\eta(t_S)\ge0$, the density of $Q_\eta$ with respect to the
uniform law, and for $A\subseteq B$ put $\rho_A:=\prod_{S\in A}\rho_S$ and $\delta_A:=\prod_{S\in A}(\rho_S-1)$, so that
$\E_{Q_\eta^{\otimes B}}F=\E_{\rm u}[\rho_BF]$. The gauge group $\{\pm1\}^{V(B)}$ acts on $T_B$ by
$(t\odot\sigma)_S:=t_S\odot\sigma_S$; the action is free, because every vertex of $V(B)$ lies in some slot of $B$. A
function $F$ on $T_B$ has \emph{charge} $\{1,2\}$ if $1,2\in V(B)$ and $F(t\odot\sigma)=\sigma_1\sigma_2F(t)$ for all
$t,\sigma$; we also call $F=0$ charged when $\{1,2\}\not\subseteq V(B)$. With $\sigma$ uniform on $\{\pm1\}^{V(B)}$, the
orthogonal projections of $L^2(T_B)$ onto gauge-invariant and onto charge-$\{1,2\}$ functions are
\[
\Pi_0F(t):=\E_\sigma F(t\odot\sigma),\qquad \Pi_{12}F(t):=\E_\sigma\bigl[\sigma_1\sigma_2F(t\odot\sigma)\bigr].
\]
Define
\[
L_B:=\Pi_0\rho_B,\qquad R_B:=\Pi_{12}\rho_B,\qquad P_B(t):=8^{-|B|}L_B(t).
\]
Then $P_B$ is the planted law of the sign array on $B$: if all slots of $B$ carry clauses, then
$\Pp\bigl((q_S)_{S\in B}=t\bigr)=\E_{x^*}\prod_{S\in B}Q_\eta(t_S\odot x^*_S)=P_B(t)$. By Bayes' rule, for $t\in\supp P_B$,
\begin{equation}\label{eq:posterior}
m_B(t):=\frac{R_B(t)}{L_B(t)}=\E\bigl[x_1^*x_2^*\bigm|h_S=1\text{ and }q_S=t_S\text{ for all }S\in B\bigr],
\end{equation}
the posterior mean of $x_1^*x_2^*$ given the clauses on $B$ alone. We set $m_B:=0$ off $\supp P_B$, and $m_B:=0$
whenever $\{1,2\}\not\subseteq V(B)$, in particular for $B=\emptyset$. The function $m_B$ has charge $\{1,2\}$, because
$R_B$ does and $L_B$ is gauge invariant. A point of $T_B$ thus serves two purposes: as an array of truth patterns, with
law $Q_\eta^{\otimes B}$, it is the argument of the certificate functions; as an array of observed signs, with law $P_B$,
it is the argument of the posterior means. Proposition~\ref{prop:mobius}(iii) below connects the two readings.

\subsection{Block Gram matrices}

For a block $B$ with $1,2\in V(B)$ let $I(B):=\{\gamma:\supp\gamma=B,\ \partial\gamma=\{1,2\}\}$. The equations
of~\eqref{eq:normalized} with $\supp\gamma=B$ involve $g_B$ only through the inner products
$\E[g_B\chi_\gamma]=\langle u^0_B,a^0_\gamma\rangle$, $\gamma\in I(B)$, whose Gram matrix is
$K_B(\gamma,\gamma'):=\langle a^0_\gamma,a^0_{\gamma'}\rangle=\prod_{S\in B}\hc_{U_S\triangle U'_S}$. The \emph{excess} of a block is
\[
e(B):=2|B|+1-|V(B)|.
\]

\needspace{13\baselineskip}
\begin{lemma}[spectrum of the block Gram matrices]\label{lem:spectrum}
Let $B$ be a block with $1,2\in V(B)$.
\begin{enumerate}[label=(\roman*)]
\item The characters $\chi_\gamma$, $\gamma\in I(B)$, form an orthonormal basis of the charge-$\{1,2\}$ functions in
  $L^2(T_B,\E_{\rm u})$; there are $2^{|B|-1+e(B)}$ of them.
\item In this basis, $K_B$ is the matrix of the operator $F\mapsto L_BF$ on charge-$\{1,2\}$ functions.
\item The eigenvalues of $K_B$ are the values $L_B(s)$, one for each gauge orbit of $s\in T_B$, and
  $L_B(s)=P_B(s)/8^{-|B|}$ is the likelihood ratio of the planted law of the signs on $B$ to the uniform law.
\item $L_B(s)=0$ if and only if $\eta=0$ and no $\sigma\in\{\pm1\}^{V(B)}$ satisfies every clause $(S,s_S)$, $S\in B$;
  when $p_0=0$, ``satisfies'' is replaced by ``not-all-equal satisfies''.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The characters $\chi_\gamma(t)=\prod_S\chi_{U_S}(t_S)$, over all assignments $(U_S)_{S\in B}$, form an orthonormal
basis of $L^2(T_B)$, and $\chi_\gamma(t\odot\sigma)=\sigma^{\partial\gamma}\chi_\gamma(t)$. Hence $\Pi_{12}\chi_\gamma=\1\{\partial\gamma=\{1,2\}\}\chi_\gamma$.
The number of charge-$\{1,2\}$ basis functions equals the number of gauge orbits, $2^{3|B|}/2^{|V(B)|}$, since the action
is free and a charged function is determined by one value per orbit.

(ii) Since $a^0_\gamma$ is the coefficient vector of $\chi_\gamma$ in an orthonormal basis of $L^2(Q_\eta^{\otimes B})$,
we have $K_B(\gamma,\gamma')=\E_{Q_\eta^{\otimes B}}[\chi_\gamma\chi_{\gamma'}]=\E_{\rm u}[\rho_B\chi_\gamma\chi_{\gamma'}]$. For a
charged $F$, $\Pi_{12}(\rho_BF)=F\,\Pi_0\rho_B=L_BF$, and therefore
\[
\sum_{\gamma'}K_B(\gamma,\gamma')\,\E_{\rm u}[\chi_{\gamma'}F]=\E_{\rm u}[\chi_\gamma\rho_BF]=\E_{\rm u}[\chi_\gamma\Pi_{12}(\rho_BF)]=\E_{\rm u}[\chi_\gamma L_BF].
\]

(iii) $L_B$ is gauge invariant, so multiplication by $L_B$ acts on the charged functions supported on one orbit as
the scalar $L_B(s)$. The identity $P_B=8^{-|B|}L_B$ was noted above.

(iv) If $\eta>0$ then $Q_\eta>0$ and $L_B>0$. If $\eta=0$, then $L_B(s)=0$ if and only if for every $\sigma$ some
$S\in B$ has $Q(s_S\odot\sigma_S)=0$, that is, $s_S\odot\sigma_S=(-,-,-)$, or, when $p_0=0$, $s_S\odot\sigma_S\in\{(-,-,-),(+,+,+)\}$.
\end{proof}

So for satisfiable plantings the block Gram matrices are singular exactly when the block carries a sign pattern that
is unsatisfiable. Such patterns occur. For the complete three-uniform hypergraph on $\{1,2,3,4\}$ (four slots, excess
$5$) at $p_0=\eta=0$, a computer enumeration shows that $8$ of the $256$ gauge orbits of sign patterns admit no
not-all-equal satisfying assignment, so by Lemma~\ref{lem:spectrum}(iii)--(iv) the matrix $K_B$ has rank $248$. This is the form
taken here by the zero entries in~\cite[Remark~2.9]{SohnWein2025}.

\needspace{14\baselineskip}
\subsection{The closed form}

\begin{proposition}[M\"obius closed form]\label{prop:mobius}
For every block $B$ define the function of $t_B$
\begin{equation}\label{eq:mobius}
g_B:=\sum_{C\subseteq B}(-1)^{|B\setminus C|}\,m_C .
\end{equation}
Then:
\begin{enumerate}[label=(\roman*)]
\item $g_B$ has charge $\{1,2\}$, and $\sum_{\emptyset\ne\beta\subseteq B}g_\beta=m_B$;
\item for every $D\ge1$, the family $(g_\beta)_{1\le|\beta|\le D}$ is a normalized certificate of degree $D$;
\item $\E_{Q_\eta^{\otimes B}}\bigl[g_B^2\bigr]=\E_{P_B}\bigl[g_B^2\bigr]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Each $m_C$ with $C\subseteq B$ is a charge-$\{1,2\}$ function of $t_C$, hence of $t_B$, or is $0$. Since $m_\emptyset=0$,
M\"obius inversion on the subsets of $B$ gives $\sum_{\beta\subseteq B}g_\beta=m_B$.

(ii) Fix $\gamma$ with $|\gamma|\le D$ and $\partial\gamma=\{1,2\}$, and let $B=\supp\gamma$.

\emph{Step 1: translation.} For $U\subseteq S$ we have $c'(U)=\hc_U-\1\{U=\emptyset\}=\E_{\rm u}[\chi_U(\rho_S-1)]$. Since
distinct slots are independent under $\E_{\rm u}$,
$\prod_{S\in B\setminus\beta}c'(U_S)\,\E_{Q_\eta^{\otimes\beta}}[g_\beta\chi_{\gamma|\beta}]=\E_{\rm u}[\chi_\gamma\,\delta_{B\setminus\beta}\,\rho_\beta\,g_\beta]$ and
$\prod_{S\in B}c'(U_S)=\E_{\rm u}[\chi_\gamma\delta_B]$. Hence~\eqref{eq:normalized} for $\gamma$ reads
$\E_{\rm u}[\chi_\gamma\Xi_B]=0$, where
\[
\Xi_B:=\delta_B-\sum_{\emptyset\ne\beta\subseteq B}\delta_{B\setminus\beta}\,\rho_\beta\,g_\beta .
\]
By Lemma~\ref{lem:spectrum}(i), the equations for all $\gamma\in I(B)$ together say $\Pi_{12}\Xi_B=0$.

\emph{Step 2: M\"obius expansion.} Expanding the products,
$\delta_{B\setminus\beta}\rho_\beta=\sum_{\beta\subseteq C\subseteq B}(-1)^{|B\setminus C|}\rho_C$ and $\delta_B=\sum_{C\subseteq B}(-1)^{|B\setminus C|}\rho_C$.
Collecting the terms with a given $C$ and using (i),
\[
\Xi_B=\sum_{C\subseteq B}(-1)^{|B\setminus C|}\,\rho_C\Bigl(1-\sum_{\emptyset\ne\beta\subseteq C}g_\beta\Bigr)=\sum_{C\subseteq B}(-1)^{|B\setminus C|}\,\rho_C\,(1-m_C).
\]

\emph{Step 3: projection.} Let $F$ be a function of $t_C$ for some $C\subseteq B$. If $1,2\in V(C)$, then
$\Pi_{12}F=\Pi^{(C)}_{12}F$, the projection computed on $T_C$, because the gauge variables outside $V(C)$ do not act on
$F$; otherwise $\Pi_{12}F=0$, because $\sigma_1$ or $\sigma_2$ averages out. For $C$ with $1,2\in V(C)$,
\[
\Pi^{(C)}_{12}\bigl[\rho_C(1-m_C)\bigr]=R_C-m_C\,L_C=0 .
\]
Indeed, $\Pi^{(C)}_{12}[\rho_Cm_C]=m_CL_C$ because $m_C$ is charged; on $\{L_C>0\}$ we have $m_CL_C=R_C$ by definition; and
where $L_C(t)=0$, the nonnegativity of $\rho_C$ forces $\rho_C(t\odot\sigma)=0$ for every $\sigma$, so $R_C(t)=0=m_C(t)$. Hence
$\Pi_{12}\Xi_B=0$.

(iii) $g_B^2$ is gauge invariant, so $\E_{\rm u}[\rho_Bg_B^2]=\E_{\rm u}[(\Pi_0\rho_B)g_B^2]=\E_{\rm u}[L_Bg_B^2]=\E_{P_B}[g_B^2]$.
\end{proof}

\begin{remark}[the block recursion]\label{rem:recursion}
Steps 1--3 apply to any family of charged functions $g_\beta$, with $G_C:=\sum_{\emptyset\ne\beta\subseteq C}g_\beta$ in place of
$m_C$ in Step 2. Inverting Step 2 gives $\rho_B(1-G_B)=\sum_{C\subseteq B}\Xi_C$, so the equations of all blocks together
are equivalent to $L_BG_B=R_B$ for every block $B$; that is, $\sum_{\emptyset\ne\beta\subseteq B}g_\beta=m_B$ on $\supp P_B$ for
every $B$. In particular every charged solution, such as the one produced by a minimal-norm block recursion (whose
solution lies in the span of the $\chi_\gamma$, $\gamma\in I(B)$), agrees with~\eqref{eq:mobius} on $\supp P_B$. Each step of
such a recursion is solvable even when $K_B$ is singular, because the right side vanishes wherever $L_B$ does. The
normalized system does not involve $\pi$, and neither does the closed form.
\end{remark}

In words, the Sohn--Wein certificate for this model is the inclusion--exclusion decomposition, over sub-blocks, of
the posterior means $\E[x_1^*x_2^*\mid\text{signs on }C]$, weighted by the planted sign law; its relation to earlier uses
of inclusion--exclusion is discussed in Section~\ref{sec:intro}. A related degeneracy arises for tree reconstruction with
zero-entry channels, where Huang and Mossel do not define their projection operators almost surely but only require the
properties that their argument uses~\cite[Remark~4.2]{HuangMossel2025}. Combining Lemma~\ref{lem:pi-removal} with
Proposition~\ref{prop:mobius},
\begin{equation}\label{eq:corr-sum}
\Corr_{\le D}(x_1^*x_2^*)^2\le\sum_{1\le|B|\le D}\pi^{|B|}(1-\pi)^{-|B|}\,\E_{P_B}\bigl[g_B^2\bigr].
\end{equation}
It remains to show that $g_B$ vanishes for most blocks and is small for the others.

%% file: sec-blocks.tex
\section{Block structure and counting}\label{sec:blocks}

By~\eqref{eq:corr-sum}, Theorem~\ref{thm:main} needs a bound on $\E_{P_B}[g_B^2]$ for every block, together with a
count of blocks. This section uses the zero field to show that most increments $g_B$ vanish, reduces the others to
finite differences over a small number of pieces, and counts the blocks that remain.

\paragraph{Incidence graphs.} The \emph{incidence graph} $\Gamma_0(B)$ of a block $B$ is the bipartite graph with vertex
nodes $V(B)$, slot nodes $B$, and an edge $v$--$S$ whenever $v\in S$. Components of $B$ are those of $\Gamma_0(B)$, and
$B$ is a \emph{hypertree} if $\Gamma_0(B)$ is a tree. The degree $\deg_B(v)$ of a vertex is the number of slots of $B$
containing it. Since $\Gamma_0(B)$ has $3|B|$ edges and $|B|+|V(B)|$ nodes, the excess
$e(B)=2|B|+1-|V(B)|$ equals the cyclomatic number of $\Gamma_0(B)$ minus the number of components plus one. The
variables $1$ and $2$ are called \emph{special}. All statements about $m_C$ and $g_B$ below are pointwise on
$\supp P_B$; note that $t\in\supp P_B$ implies $t_C\in\supp P_C$ for $C\subseteq B$, since $\rho_S\ge0$.

\begin{lemma}[invariances of posterior means]\label{lem:invariance}
Let $C$ be a block.
\begin{enumerate}[label=(\roman*)]
\item If $S\in C$ contains two non-special vertices of degree $1$ in $C$, then $m_C=m_{C\setminus\{S\}}$.
\item If $C=C'\sqcup C''$ with $V(C')\cap V(C'')=\emptyset$ and $1,2\notin V(C'')$, then $m_C=m_{C'}$.
\item If $1$ and $2$ lie in different components of $C$, and the component of $1$ or the component of $2$ is a
  hypertree, then $m_C=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $u,w$ be the two vertices and $v$ the third vertex of $S$. By~\eqref{eq:fourier},
$8Q_\eta(t_S\odot\sigma_S)=\sum_{U\subseteq S}\hc_U\chi_U(t_S)\sigma^U$, and averaging over $\sigma_u,\sigma_w$ leaves
$\hc_\emptyset+\hc_{\{v\}}t_{S,v}\sigma_v=1$, by zero field. Neither $\sigma_u$ nor $\sigma_w$ occurs elsewhere in
$L_C$ or $R_C$, so $L_C=L_{C\setminus\{S\}}$ and $R_C=R_{C\setminus\{S\}}$. (If $v$ is special and lies in no other slot,
both sides vanish.)

(ii) The gauge average factorizes: $L_C=L_{C'}L_{C''}$ and $R_C=R_{C'}L_{C''}$, and $L_{C''}>0$ on the support.

(iii) Say the component $C_1$ of $1$ is a hypertree. The average factorizes as in (ii), and $R_C$ contains the factor
$R^{(1)}:=\E_\sigma[\sigma_1\rho_{C_1}(t\odot\sigma)]$. Expanding each factor $\rho_S$ as in (i),
$\rho_{C_1}(t\odot\sigma)=\sum_\gamma\bigl(\prod_S\hc_{U_S}\chi_{U_S}(t_S)\bigr)\sigma^{\partial\gamma}$, over assignments
$\gamma=(U_S)_{S\in C_1}$, so $R^{(1)}$ collects the terms with $\partial\gamma=\{1\}$. Only $\gamma$ with
$|U_S|\in\{0,2,3\}$ have nonzero coefficient. For such $\gamma$, consider the subgraph $H$ of $\Gamma_0(C_1)$ with
edges $v$--$S$ for $v\in U_S$: slot nodes have degree $0$, $2$ or $3$ in $H$, and $\partial\gamma=\{1\}$ means that
vertex $1$ has odd degree and all other vertex nodes have even degree. Since $H$ is a forest, a component of $H$ with
an edge has at least two leaves, each a vertex node of odd degree; only vertex $1$ qualifies. Hence $H$ has no edges,
$\gamma=0$ and $\partial\gamma=\emptyset$. So $R^{(1)}=0$ and $m_C=0$.
\end{proof}

\needspace{9\baselineskip}
\begin{definition}[good blocks]\label{def:good}
A block $B$ is \emph{good} if
\begin{enumerate}
\item[(G1)] $1,2\in V(B)$;
\item[(G2)] $B$ is \emph{reduced}: no slot of $B$ contains two non-special vertices of degree $1$ in $B$;
\item[(G3)] every component of $B$ contains $1$ or $2$;
\item[(G4)] if $1$ and $2$ lie in different components, neither component is a hypertree.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:good}
If $B$ is not good, then $g_B=0$ on $\supp P_B$.
\end{lemma}

\begin{proof}
If (G1) fails, every $m_C$, $C\subseteq B$, vanishes. If (G2) fails, fix a slot $S$ with two non-special vertices of
degree $1$ in $B$; they have degree $1$ in $C\cup\{S\}$ for every $C\subseteq B\setminus\{S\}$, so
$m_{C\cup\{S\}}=m_C$ by Lemma~\ref{lem:invariance}(i), and the terms of~\eqref{eq:mobius} cancel in pairs. If (G3)
fails, let $X$ be a component of $B$ without special vertices and fix $S\in X$. For $C\subseteq B\setminus\{S\}$, the blocks
$C\setminus X$ and $(C\cup\{S\})\cap X$ are vertex-disjoint, so Lemma~\ref{lem:invariance}(ii) gives
$m_{C\cup\{S\}}=m_{C\setminus X}=m_C$, and again the terms cancel in pairs. If (G1)--(G3) hold and (G4) fails, $B$ has
exactly two components $X_1\ni1$ and $X_2\ni2$, one of them a hypertree. For $C\subseteq B$ with $1,2\in V(C)$, the
variables $1$ and $2$ lie in different components of $C$, and the component of $1$ in $C$ is a connected
sub-hypergraph of $X_1$, so it is a hypertree if $X_1$ is (and likewise for $2$). Lemma~\ref{lem:invariance}(iii) gives
$m_C=0$ for every $C$.
\end{proof}

Goodness is thus necessary for $g_B\ne0$, but not sufficient: a good block can still have $g_B\equiv0$, for instance when
one of its chains of clauses returns to the branch vertex it starts from, so that its kernel in Lemma~\ref{lem:chain}
below is a constant.

\subsection{Pieces}

Let $B$ be good. Call a non-special vertex of degree $1$ in $B$ \emph{private}. By (G2) each slot contains at most one
private vertex. The \emph{pruned graph} $\Gamma(B)$ is $\Gamma_0(B)$ with the private vertices deleted. In $\Gamma(B)$
every slot node has degree $2$ or $3$, and every vertex node has degree at least $2$ unless it is special. The
\emph{branch nodes} are the nodes of $\Gamma(B)$ of degree different from $2$, together with $1$ and $2$; a slot node of
degree $3$ is a \emph{branch slot}. A \emph{branch path} is a walk in $\Gamma(B)$ between two branch nodes (possibly the
same one) whose interior nodes are not branch nodes, traversed once; its \emph{length} $\ell_p$ is the number of slot
nodes in its interior. By (G3) every component of $\Gamma(B)$ contains a branch node, so every edge of $\Gamma(B)$ lies on
exactly one branch path, and every slot that is not a branch slot lies in the interior of exactly one branch path.

\begin{definition}[pieces]\label{def:pieces}
The \emph{pieces} of a good block $B$ are the singletons $\{S\}$ of branch slots, and the sets of interior slots of the
branch paths of length $\ell_p\ge1$. They partition $B$; let $\mathcal P(B)$ be the set of pieces and $|\mathcal P(B)|$ its
size.
\end{definition}

Branch paths of length $0$ (a branch slot adjacent to a branch vertex, or two branch slots sharing a vertex of degree
$2$) are not pieces. Figure~\ref{fig:pieces} shows an example.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  vnode/.style={circle,draw,thick,minimum size=6mm,inner sep=0pt,font=\small},
  snode/.style={rectangle,draw,thick,minimum size=5mm,inner sep=0pt,font=\scriptsize},
  pnode/.style={circle,draw=gray,fill=gray!25,minimum size=2.2mm,inner sep=0pt},
  pedge/.style={gray,densely dashed}]
\node[vnode,fill=black!12] (one) at (0,0) {$1$};
\node[vnode,fill=black!12] (two) at (9,0) {$2$};
\node[snode,fill=blue!18] (S1) at (2.2,1.5) {$S_1$};
\node[vnode] (a) at (4.5,1.5) {$a$};
\node[snode,fill=blue!18] (S2) at (6.8,1.5) {$S_2$};
\node[snode,fill=red!25,minimum size=6mm] (S3) at (2.2,-1.3) {$S_3$};
\node[vnode] (b) at (4.5,-0.6) {$b$};
\node[snode,fill=green!25] (S4) at (6.8,-0.6) {$S_4$};
\node[vnode] (c) at (4.5,-2.0) {$c$};
\node[snode,fill=orange!35] (S5) at (6.8,-2.0) {$S_5$};
\draw[thick] (one)--(S1)--(a)--(S2)--(two);
\draw[thick] (one)--(S3)--(b)--(S4)--(two);
\draw[thick] (S3)--(c)--(S5)--(two);
\node[pnode] (w1) at (2.2,2.4) {}; \draw[pedge] (S1)--(w1);
\node[pnode] (w2) at (6.8,2.4) {}; \draw[pedge] (S2)--(w2);
\node[pnode] (w4) at (6.8,0.2) {}; \draw[pedge] (S4)--(w4);
\node[pnode] (w5) at (6.8,-2.8) {}; \draw[pedge] (S5)--(w5);
\draw[densely dashed,rounded corners=4pt] (1.65,1.0) rectangle (7.35,1.98);
\node[font=\scriptsize,anchor=south] at (4.5,1.98) {piece $\{S_1,S_2\}$};
\node[font=\scriptsize,anchor=north] at (2.2,-1.75) {branch slot};
\end{tikzpicture}
\caption{A good block with five slots, $S_1=\{1,a,\cdot\}$, $S_2=\{a,2,\cdot\}$, $S_3=\{1,b,c\}$, $S_4=\{b,2,\cdot\}$,
$S_5=\{c,2,\cdot\}$, drawn as its incidence graph (circles: vertices; squares: slots). The grey dots are the private
vertices, deleted in the pruned graph. The branch nodes are $1$, $2$ and the branch slot $S_3$, and there are four
branch paths: $1\,S_1\,a\,S_2\,2$ (length $2$), $1\,S_3$ (length $0$), $S_3\,b\,S_4\,2$ and $S_3\,c\,S_5\,2$ (length $1$
each). The four pieces are $\{S_1,S_2\}$ (dashed box), $\{S_3\}$, $\{S_4\}$ and $\{S_5\}$. Here $|B|=5$, $|V(B)|=9$ and $e(B)=2$. By Lemma~\ref{lem:pieces}, the posterior mean
on a sub-block depends only on which of the four pieces it contains completely, so the M\"obius sum over $2^5$
sub-blocks collapses to $2^4$ terms.}
\label{fig:pieces}
\end{figure}

\begin{lemma}[counts]\label{lem:counts}
Let $B$ be good with excess $e$. Then $e\ge0$; the number of branch slots is at most $2e$; the number of branch nodes
is at most $2e+2$; the number of branch paths is $e-1$ plus the number of branch nodes, hence at most $3e+1$; and
$|\mathcal P(B)|\le5e+1$. Moreover $e=0$ if and only if $B$ is a linear path, and $e\ge1$ if $B$ has two components.
\end{lemma}

\begin{proof}
Deleting a private vertex removes one node and one edge, so $\Gamma(B)$ has $E'$ edges and $N'$ nodes with
$E'-N'=3|B|-|B|-|V(B)|=e-1$. Hence $\sum_{\text{nodes}}(\deg-2)=2(e-1)$. There are no isolated nodes, and only the
special vertices can have degree $1$, so $\sum_{\deg\ge3}(\deg-2)=2(e-1)+\#\{\deg=1\}\le2e$. This gives $e\ge0$, at
most $2e$ nodes of degree at least $3$ (in particular at most $2e$ branch slots), and at most $2e+2$ branch nodes. Each
branch path has two ends at branch nodes, and each edge at a branch node is the end of one branch path, so the number of
branch paths is $\frac12\sum_{\rm branch}\deg=\frac12\sum_{\rm branch}(\deg-2)+\#{\rm branch}$; since non-branch nodes
have degree $2$, $\sum_{\rm branch}(\deg-2)=2(e-1)$. Then $|\mathcal P(B)|\le(3e+1)+2e$.

If $e=0$, both special vertices have degree $1$ and all other nodes degree $2$, so each component of $\Gamma(B)$ is a
path or a cycle. A cycle would contain no special vertex, against (G3), and a path component must join $1$ to $2$. Thus
$\Gamma(B)$ is one path from $1$ to $2$ whose slot nodes have degree $2$, that is, each slot has one private vertex: $B$ is
a linear path. Conversely a linear path has $|V(B)|=2|B|+1$. If $B$ has two components, both contain a cycle by (G4), so
the cyclomatic number is at least $2$ and $e\ge1$.
\end{proof}

\begin{lemma}[piece expansion]\label{lem:pieces}
Let $B$ be good, and for a set $\mathcal R\subseteq\mathcal P(B)$ of pieces write $\tilde m(\mathcal R):=m_{\bigcup\mathcal R}$. For
$C\subseteq B$ let $\mathcal R(C)$ be the set of pieces contained in $C$. Then $m_C=\tilde m(\mathcal R(C))$ on $\supp P_B$ for every
$C\subseteq B$, and
\begin{equation}\label{eq:piece-sum}
g_B=\sum_{\mathcal R\subseteq\mathcal P(B)}(-1)^{|\mathcal P(B)|-|\mathcal R|}\,\tilde m(\mathcal R),
\end{equation}
the sum running over all sets of pieces. In particular $|g_B|\le2^{|\mathcal P(B)|}\le2^{5e+1}$.
\end{lemma}

\begin{proof}
Call $S\in C$ a \emph{leaf slot} of $C$ if it contains two non-special vertices of degree $1$ in $C$; removing a leaf
slot does not change the posterior mean (Lemma~\ref{lem:invariance}(i)), and removing slots never destroys the leaf
property of another slot. Let $p$ be a branch path whose slots $S^{(1)},\dots,S^{(\ell)}$ (in order along $p$) are not
all in $C$. Consecutive slots $S^{(i)},S^{(i+1)}$ share a vertex $v_i$ of degree $2$ in $B$, and each $S^{(i)}$ contains
a private vertex $w_i$. Take a maximal run $S^{(a)},\dots,S^{(b)}$ of slots of $p$ lying in $C$, and suppose
$S^{(b+1)}\notin C$ (the case $S^{(a-1)}\notin C$ is symmetric). Then $v_b$ and $w_b$ have degree $1$ in $C$, so
$S^{(b)}$ is a leaf slot; after its removal $S^{(b-1)}$ is one; and so on down to $S^{(a)}$. Removing in this way every
run of every branch path not contained in $C$ leaves exactly $\bigcup\mathcal R(C)$, because the remaining slots are the branch
slots in $C$ and the slots of the branch paths contained in $C$. This proves $m_C=\tilde m(\mathcal R(C))$.

In~\eqref{eq:mobius}, group the sets $C$ by $\mathcal R(C)$. Since the pieces partition $B$, the sum of $(-1)^{|B\setminus C|}$
over the $C$ with $\mathcal R(C)=\mathcal R$ factorizes over pieces: a piece $P\in\mathcal R$ contributes $1$, and a piece
$P\notin\mathcal R$
contributes $\sum_{X\subsetneq P}(-1)^{|P\setminus X|}=-1$, because $P\ne\emptyset$. This is~\eqref{eq:piece-sum}, and
$|\tilde m|\le1$.
\end{proof}

\subsection{Counting good blocks}

Two blocks have the same \emph{type} if a bijection of $[n]$ fixing $1$ and $2$ maps one onto the other. The quantity
$\E_{P_B}[g_B^2]$ depends only on the type of $B$, because relabelling the variables other than $1$ and $2$ maps the
posterior means $m_C$ to those of the relabelled sub-blocks. Let $N(t,e)$ be the number of types of good blocks with
$|B|=t$ and $e(B)=e$.

\begin{lemma}[counting]\label{lem:counting}
There is an absolute constant $C_0$ such that $N(t,e)\le(C_0t)^{C_0(e+1)}$ for all $t\ge1$ and $e\ge0$. Each type with
$|B|=t$ and $e(B)=e$ has at most $n^{2t-1-e}$ blocks.
\end{lemma}

\begin{proof}
The \emph{skeleton} of a good block is the multigraph whose nodes are its branch nodes, each marked as a vertex node
or a slot node and with $1$ and $2$ marked, and whose edges are its branch paths. The skeleton together with the
lengths $\ell_p\in\{0,\dots,t\}$ determines the type: subdividing each edge into an alternating path with $\ell_p$
interior slot nodes recovers $\Gamma(B)$, and attaching a new private vertex to every slot node of degree $2$ recovers
$\Gamma_0(B)$, hence $B$ up to relabelling. By Lemma~\ref{lem:counts} the skeleton has $k\le2e+2$ nodes and $m\le3e+1$
edges. For given $k$ and $m$ there are at most $2^kk^2$ markings, at most $(k^2)^m$ choices of the edges as ordered
pairs of endpoints, and at most $(t+1)^m$ choices of lengths. Summing over $k$ and $m$,
\[
N(t,e)\le(2e+3)(3e+2)\,2^{2e+2}(2e+2)^{2}(2e+2)^{2(3e+1)}(t+1)^{3e+1}.
\]
Since $|V(B)|\ge3$, we have $e\le2t-2$, so every factor is at most $(C_0t)^{C_0(e+1)}$ for a suitable absolute $C_0$. A
labelled copy of a type is fixed by an injection of the $|V(B)|-2=2t-1-e$ non-special vertices into $[n]$.
\end{proof}

%% file: sec-analytic.tex
\section{The analytic bound}\label{sec:analytic}

The crude bound $|g_B|\le2^{5e+1}$ of Lemma~\ref{lem:pieces} does not decay with $|B|$. A good block of excess $e$
consists of at most $3e+1$ chains of clauses, joined at boundedly many branch nodes, and a long chain transmits the
correlation $\lambda_\eta$ once per clause. The point of this section is that the mixed finite difference
in~\eqref{eq:piece-sum} gains this factor for every chain at once, with a loss depending only on $e$.

For the stochastic block model the corresponding estimate is~\cite[Proposition~6.9]{SohnWein2025}, a bound on
conditional moments given the labels of a vertex set, proved by induction on the excess with a loss exponential in the
excess. Here the clauses are three-body interactions with hard constraints, and we use an analytic argument instead. Its
loss is factorial in the excess, weaker in form than the exponential loss for the block model; Remark~\ref{rem:fat-theta}
shows that for this certificate a factorial loss cannot be avoided.

\begin{theorem}[decay of the increments]\label{thm:analytic}
Let $p_0\in[0,\frac14)$, $\eta\in[0,1)$, and let $B$ be a good block of excess $e$. For every $t\in\supp P_B$,
\[
|g_B(t)|\le A(e)\,|\lambda_\eta|^{|B|},\qquad A(e):=3\cdot2^{5e+2}\bigl(5(3e+2)\bigr)^{3e+2}|\lambda_\eta|^{-2e}.
\]
Consequently $\E_{P_B}[g_B^2]\le A(e)^2\lambda_\eta^{2|B|}$.
\end{theorem}

The constant depends on $(p_0,\eta)$ only through $|\lambda_\eta|$. No eigenvalue of a Gram matrix and no lower bound
on $Q_\eta$ enters, so exact satisfiable plantings ($\eta=0$) are covered. The proof writes the posterior means as a
ratio of two multi-affine polynomials in one variable per piece, extends holomorphically in the variables of long
chains, and applies Cauchy's estimate on a polydisc.

\paragraph{Chains of clauses.} Let $B$ be good. The \emph{core} $V_{\rm c}$ is the set of branch vertex nodes together
with all vertices of branch slots. Let $p$ be a branch path of length $\ell\ge1$, with interior slots
$S^{(1)},\dots,S^{(\ell)}$ in order. Then $S^{(i)}=\{v_{i-1},v_i,w_i\}$, where $w_i$ is private, $v_1,\dots,v_{\ell-1}$
are the interior vertices of $p$, and $v_0=:a_p$, $v_\ell=:b_p$ lie in the core: $v_0$ is the branch vertex at the end
of $p$, or, if that end is a branch slot, the vertex that slot shares with $S^{(1)}$; likewise for $v_\ell$. Every vertex
of $B$ outside the core is private or an interior vertex of exactly one branch path.

\begin{lemma}[chain kernel]\label{lem:chain}
For $t\in T_B$ and $\sigma_{a_p},\sigma_{b_p}$ fixed, averaging $\prod_{i=1}^\ell \rho_{S^{(i)}}(t\odot\sigma)$ over
$\sigma_{w_1},\dots,\sigma_{w_\ell}$ and $\sigma_{v_1},\dots,\sigma_{v_{\ell-1}}$ gives $1+x_p\,\sigma_{a_p}\sigma_{b_p}$, where
\[
x_p:=\lambda_\eta^\ell\prod_{i=1}^\ell t_{S^{(i)},v_{i-1}}\,t_{S^{(i)},v_i},\qquad |x_p|=|\lambda_\eta|^\ell .
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:fourier}, $\rho_S(t\odot\sigma)=1+\lambda_\eta\sum_{\{u,v\}\subseteq S}t_{S,u}t_{S,v}\sigma_u\sigma_v+\tau_\eta\chi_S(t_S)\sigma^S$,
the first-order terms being absent by zero field. Averaging over $\sigma_{w_i}$ leaves
$1+\lambda_\eta\eps_i\sigma_{v_{i-1}}\sigma_{v_i}$ with $\eps_i=t_{S^{(i)},v_{i-1}}t_{S^{(i)},v_i}$. In the product over $i$, a
monomial survives the average over $\sigma_{v_1},\dots,\sigma_{v_{\ell-1}}$ only if, for each $1\le i<\ell$, it contains
both or neither of the factors $i$ and $i+1$; so only the empty and the full products remain.
\end{proof}

\paragraph{The posterior mean as a function of the pieces.} Fix $t\in\supp P_B$. Attach a complex variable $z_P$ to
each piece $P$; for a path piece write $z_p$ and $x_p$ as in Lemma~\ref{lem:chain}, and for a branch slot $S$ write
$z_S$. With $\sigma$ uniform on $\{\pm1\}^{V_{\rm c}}$, let
\begin{equation}\label{eq:mz}
\begin{gathered}
\mathcal N(z):=\E_\sigma\bigl[\sigma_1\sigma_2\,\Omega_z(\sigma)\bigr],\qquad
\mathcal L(z):=\E_\sigma\bigl[\Omega_z(\sigma)\bigr],\\
\Omega_z(\sigma):=\prod_p\bigl(1+z_px_p\sigma_{a_p}\sigma_{b_p}\bigr)\prod_S\bigl(1+z_S(\rho_S(t\odot\sigma)-1)\bigr),
\end{gathered}
\end{equation}
the products running over path pieces and branch slots; each $\rho_S$ with $S$ a branch slot depends only on the core
spins. For a set $\mathcal R\subseteq\mathcal P(B)$ of pieces, let $\1_{\mathcal R}\in\{0,1\}^{\mathcal P(B)}$ be its indicator.
Integrating out the non-core spins with Lemma~\ref{lem:chain}, and noting that an absent piece contributes the factor
$1$ and that core spins outside $V(\bigcup\mathcal R)$ average out, gives $\mathcal L(\1_{\mathcal R})=L_{\bigcup\mathcal R}>0$ and
$\mathcal N(\1_{\mathcal R})=R_{\bigcup\mathcal R}$. Hence $\tilde m(\mathcal R)=\mathcal N(\1_{\mathcal R})/\mathcal L(\1_{\mathcal R})$, and
by~\eqref{eq:piece-sum}
\begin{equation}\label{eq:mixed-difference}
g_B=\Bigl(\prod_{P\in\mathcal P(B)}\Delta_P\Bigr)m(0),\qquad m:=\mathcal N/\mathcal L,
\end{equation}
where $\Delta_P$ is the unit forward difference in the variable $z_P$.

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
Write $\lambda=\lambda_\eta$ and $K:=|\mathcal P(B)|$, and recall from Lemma~\ref{lem:counts} that $B$ has at most $2e$ branch slots
and at most $3e+1$ path pieces.

\emph{Step 1: long and short chains.} Put $r:=0.4/(3e+2)$. Call a path piece $p$ \emph{long} if $|x_p|\le r/2$ and
\emph{short} otherwise, and let $\Lambda$ be the set of long path pieces. Fix the variables of the short path pieces and
of the branch slots at values $\omega\in\{0,1\}$, and let $\varpi_\omega(\sigma)$ be the product of their factors
in~\eqref{eq:mz}. Each path factor is at least $1-|\lambda|>0$, and each slot factor equals $1$ or $\rho_S\ge0$, so
$\varpi_\omega\ge0$. Since $L_B(t)>0$, some $\sigma\in\{\pm1\}^{V(B)}$ has $\rho_S(t\odot\sigma)>0$ for all $S\in B$; at its core
restriction, $\varpi_\omega>0$ for every $\omega$. Hence $\E_\sigma\varpi_\omega>0$. This is the only point where the support of
$Q_\eta$ matters.

\emph{Step 2: a bound on a polydisc.} Let $z\in\C^\Lambda$ with $|z_px_p|\le r$ for $p\in\Lambda$. Then
\[
\prod_{p\in\Lambda}(1+z_px_p\sigma_{a_p}\sigma_{b_p})=1+E(\sigma),\qquad |E(\sigma)|\le(1+r)^{|\Lambda|}-1\le\exp(0.4)-1<\tfrac12,
\]
since $|\Lambda|\,r\le(3e+1)r<0.4$. Therefore $|\mathcal N|\le\frac32\E_\sigma\varpi_\omega$ and
${\rm Re}\,\mathcal L\ge\frac12\E_\sigma\varpi_\omega>0$. So
$z\mapsto m(z,\omega)$ is holomorphic on a neighbourhood of the closed polydisc $\{|z_p|\le R_p,\ p\in\Lambda\}$,
$R_p:=r/|x_p|\ge2$, and $|m|\le3$ there.

\emph{Step 3: Cauchy's estimate.} For $u\in[0,1]^\Lambda$ the closed polydisc of radii $R_p-1$ around $u$ lies in the
polydisc of Step 2, so the mixed derivative $\partial^\Lambda:=\prod_{p\in\Lambda}\partial/\partial z_p$ satisfies
$|\partial^\Lambda m(u,\omega)|\le3\prod_{p\in\Lambda}(R_p-1)^{-1}\le3\prod_{p\in\Lambda}2|x_p|/r$, using $R_p-1\ge R_p/2$. The mixed
unit difference in the long variables is $\int_{[0,1]^\Lambda}\partial^\Lambda m(u,\omega)\,du$, so its absolute value obeys the
same bound. (If $\Lambda=\emptyset$, the difference is $m(0,\omega)$, which has absolute value at most $1$.)

\emph{Step 4: the remaining differences.} By~\eqref{eq:mixed-difference}, $g_B$ is a signed sum, over the
$2^{K-|\Lambda|}$ values of $\omega$, of the long-variable differences of Step 3. Hence
$|g_B(t)|\le3\cdot2^{K}\prod_{p\in\Lambda}2|x_p|/r$.

\emph{Step 5: bookkeeping.} The pieces partition $B$, so $|B|$ is the number of branch slots plus $\sum_p\ell_p$. For a
short path piece, $(2/r)|\lambda|^{\ell_p}=2|x_p|/r>1$. Therefore
\[
\prod_{p\in\Lambda}\frac{2|x_p|}r\le\prod_{\text{all path pieces}}\frac2r|\lambda|^{\ell_p}\le\Bigl(\frac2r\Bigr)^{3e+1}|\lambda|^{|B|-2e},
\]
using $2/r\ge1$, at most $3e+1$ path pieces, at most $2e$ branch slots and $|\lambda|<1$. With $2/r=5(3e+2)$ and
$2^K\le2^{5e+1}$ this gives $|g_B(t)|\le3\cdot2^{5e+1}(5(3e+2))^{3e+1}|\lambda|^{-2e}|\lambda|^{|B|}\le A(e)|\lambda|^{|B|}$; the
constant $A(e)$ in the statement is this bound rounded up. The bound on $\E_{P_B}[g_B^2]$ follows.
\end{proof}

\begin{remark}[the factor $|\lambda_\eta|^{-2e}$]\label{rem:triple}
The loss $|\lambda_\eta|^{-2e}$ comes from branch slots, which pass on the correlation through the cubic coefficient
$\tau_\eta$ rather than through $\lambda_\eta$. For $B=\{\{1,3,4\},\{2,3,4\}\}$, which is good
with $e=1$, both slots are branch slots, $g_B=m_B$, and expanding $\rho_{\{1,3,4\}}\rho_{\{2,3,4\}}$ as in Lemma~\ref{lem:chain} shows
that $R_B$ is a sum of two terms $\pm\lambda_\eta^2$ and one term $\pm\tau_\eta^2$, while $L_B=1\pm\lambda_\eta^2$. So for suitable
sign patterns $|g_B|$ is of order $\tau_\eta^2=(\tau_\eta/\lambda_\eta)^2|\lambda_\eta|^{|B|}$, which is large compared with
$|\lambda_\eta|^{|B|}$ when $p_0$ is close to $\frac14$; a brute-force evaluation of $g_B$ over the sign patterns confirms
this. So the factor $|\lambda_\eta|^{-2}$ is needed at $e=1$. We do not know whether the full factor $|\lambda_\eta|^{-2e}$ is
needed for larger $e$.
\end{remark}

\begin{remark}[factorial dependence on the excess]\label{rem:fat-theta}
The dependence of $A(e)$ on $e$ is of the form $(Ce)^{Ce}$, and growth of this kind is genuinely present in the
certificate. Let $B_{k,\ell}$ consist of $k$ linear chains of $\ell$ slots each, all joining $1$ to $2$ and otherwise
vertex-disjoint, each slot with its own private vertex. It is good, with $|B|=k\ell$ and $e=k-1$, and its pieces are the $k$ chains. With
no branch slots, the core is $\{1,2\}$ and~\eqref{eq:mz} gives, for real $z$,
\[
m(z)=\frac{\prod_p(1+z_px_p)-\prod_p(1-z_px_p)}{\prod_p(1+z_px_p)+\prod_p(1-z_px_p)}=\tanh\Bigl(\sum_p\artanh(z_px_p)\Bigr).
\]
Then
\[
g_B=\int_{[0,1]^k}\tanh^{(k)}\Bigl(\sum_p\artanh(u_px_p)\Bigr)\prod_p\frac{x_p}{1-u_p^2x_p^2}\,du,
\]
and as $\ell\to\infty$,
\[
\frac{|g_{B_{k,\ell}}|}{|\lambda_\eta|^{k\ell}}\longrightarrow\bigl|\tanh^{(k)}(0)\bigr|,
\]
uniformly in $t$. The values $|\tanh^{(k)}(0)|=2,16,272,7936$ for $k=3,5,7,9$ grow factorially along odd $k$. So no bound
of the form $C^{e+1}|\lambda_\eta|^{|B|}$ holds for the increments, and $\E_{P_B}[g_B^2]/\lambda_\eta^{2|B|}\to\tanh^{(k)}(0)^2$.
This concerns the certificate norm, which bounds $\Corr_{\le D}^2$ from above; it does not show that $\Corr_{\le D}$
itself has such growth. The factorial loss is harmless in Section~\ref{sec:proof}, because a block of excess $e$ has only
$n^{2|B|-1-e}$ embeddings.
\end{remark}

%% file: sec-proof.tex
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We now assemble the bound. Write $\lambda=\lambda_\eta\ne0$ and $\kappa=\kappa_\eta$, and recall that
$\pi=6\alpha/((n-1)(n-2))$.

\emph{Step 1: reduction to good blocks.} By~\eqref{eq:corr-sum} and Lemma~\ref{lem:good},
\begin{equation}\label{eq:good-sum}
\Corr_{\le D}(x_1^*x_2^*)^2\le\sum_{t=1}^D\pi^t(1-\pi)^{-t}\sum_{\substack{B\text{ good}\\|B|=t}}\E_{P_B}\bigl[g_B^2\bigr].
\end{equation}
The good blocks include those in which $1$ and $2$ lie in different components; by Lemma~\ref{lem:counts} they have
excess at least $1$.

\emph{Step 2: linear paths.} By Lemma~\ref{lem:counts}, the good blocks of excess $0$ are the linear paths. A linear path
has one piece, the branch path from $1$ to $2$, so $g_B=m_B-\tilde m(\emptyset)=m_B$, and Lemma~\ref{lem:chain} with core
$\{1,2\}$ gives $m_B=x_p$ with $|x_p|=|\lambda|^t$. Hence $\E_{P_B}[g_B^2]=\lambda^{2t}$, and by
Proposition~\ref{prop:null} the linear paths of length $t$ contribute at most $(1-\pi)^{-t}\kappa^t/(n-1)$
to~\eqref{eq:good-sum}.

\emph{Step 3: blocks with excess.} Fix $e\ge1$. By Lemma~\ref{lem:counting} and Theorem~\ref{thm:analytic}, the good
blocks with $|B|=t$ and $e(B)=e$ contribute at most $\pi^t(1-\pi)^{-t}N(t,e)\,n^{2t-1-e}A(e)^2\lambda^{2t}$. Since
$n^{2t}\pi^t\lambda^{2t}=\kappa^t\theta_n^t$ with $\theta_n:=n^2/((n-1)(n-2))$, this is
\[
\frac{\kappa^t}n\,(1-\pi)^{-t}\theta_n^t\;N(t,e)A(e)^2\,n^{-e}.
\]

\emph{Step 4: the finite-size factors.} Suppose $n\ge10$ and $12\alpha n\le(n-1)(n-2)$. Then $\theta_n\le1+4/n$ and
$\pi\le1/(2n)$, so $(1-\pi)^{-1}\le1+2\pi\le\exp(1/n)$. For $t\le D\le n$ this gives
$(1-\pi)^{-t}\theta_n^t\le\exp(5t/n)\le\exp(5)$ and, using $\exp(x)\le1+2x$ on $[0,1]$ and $1/(n-1)\le(1+2/n)/n$,
\[
\frac{(1-\pi)^{-t}}{n-1}\le\frac1n\Bigl(1+\frac2n\Bigr)\Bigl(1+\frac{2t}n\Bigr)\le\frac1n\Bigl(1+\frac{8D}n\Bigr).
\]

\emph{Step 5: the sum over the excess.} From the definition of $A(e)$, $A(e)^2\le(30(e+1))^{14(e+1)}|\lambda|^{-4(e+1)}$.
Together with Lemma~\ref{lem:counting} and $e+1\le2t$, this gives
\[
N(t,e)A(e)^2\le(C_1t)^{C_1(e+1)},\qquad C_1:=\max\{60,\,|\lambda|^{-4},\,C_0+15\},
\]
a constant depending only on $|\lambda|$. Put $\delta:=1/(4C_1)$ and assume $n\ge C_1^{4C_1}$. For $t\le D\le n^\delta$ we then
have $(C_1D)^{C_1}\le C_1^{C_1}n^{1/4}\le n^{1/2}\le n/2$, so
\[
\sum_{e\ge1}N(t,e)A(e)^2n^{-e}\le(C_1D)^{C_1}\sum_{e\ge1}\Bigl(\frac{(C_1D)^{C_1}}n\Bigr)^e\le\frac{2(C_1D)^{2C_1}}n .
\]

\emph{Step 6: conclusion.} Let $n_0$ be the least integer such that every $n\ge n_0$ satisfies $n\ge10$,
$12\alpha n\le(n-1)(n-2)$ and $n\ge C_1^{4C_1}$; it depends only on $\alpha$ and $|\lambda|$. For $n\ge n_0$ and
$1\le D\le n^\delta$, Steps 1--5 give
\[
\Corr_{\le D}(x_1^*x_2^*)^2\le\frac1n\sum_{t=1}^D\kappa^t\Bigl(1+\frac{8D}n+\frac{2\exp(5)(C_1D)^{2C_1}}n\Bigr)
\le\frac1n\Bigl(1+\frac{CD^C}n\Bigr)\sum_{t=1}^D\kappa^t
\]
with $C:=\max\{2C_1,\,8+2\exp(5)\,C_1^{2C_1}\}$, which depends only on $|\lambda|$. This proves Theorem~\ref{thm:main}.
\qed

\medskip
Neither $\kappa\le1$ nor the value of $\alpha$ is used beyond the choice of $n_0$: every block with $t$ slots carries the same factor $\kappa^t$, and each unit of excess costs a factor
$n^{-1}$ in the number of embeddings while gaining at most the factor $(C_1D)^{C_1}$, polynomial in $D$. This is the
same mechanism as in~\cite[Section~6]{SohnWein2025}, and it is why the factorial growth of $A(e)$
(Remark~\ref{rem:fat-theta}) is harmless for $D\le n^\delta$.

%% file: sec-it.tex
\section{The information-theoretic side and the gap}\label{sec:it}

In this section $\eta=0$. Multiplying the three literal signs of a clause gives a parity check on $x^*$ that fails
with probability $\nu=Q(t_1t_2t_3=-1)=(1-4p_0)/2$, the parity flip probability; this reduction of the CDC planting to a noisy 3-XOR system is noted by
Barthel et al.~\cite[p.~3]{Barthel2002}. We show by the first-moment method, in the form used by Gu and
Pandey~\cite[Theorem~2]{GuPandey2024} for hypergraph block models, that the parity checks alone allow weak recovery when
$\alpha(\ln2-h(\nu))>\ln2$. The argument is usually written for a fixed number of clauses; we carry it out directly in the
independent-slot model. Information-theoretic thresholds for planted factor models with strictly positive weights are
studied by Mossel, Sly and Sohn, who note that the comparison of the information-theoretic threshold with the KS
threshold is open in general~\cite[p.~13]{MSS2024}; satisfiable plantings, whose weights vanish on violated clauses, are
outside that setting.

For $y\in\{\pm1\}^n$ let $\mathrm{Viol}(y):=\#\{S:h_S=1,\ \prod_{v\in S}q_{S,v}y_v=-1\}$, and recall $M=\sum_Sh_S$. Write
$\KL(a\|b):=a\ln\frac ab+(1-a)\ln\frac{1-a}{1-b}$, so that $\KL(\nu\|\frac12)=\ln2-h(\nu)$.

\begin{theorem}[Theorem~\ref{thm:it}, strong form]\label{thm:it-strong}
Let $p_0\in[0,\frac14]$, $\eta=0$, and $\alpha(\ln2-h(\nu))>\ln2$. There are $\rho_0,\xi>0$ such that, with probability
$1-o(1)$ as $n\to\infty$, both $\mathrm{Viol}(x^*)\le(\nu+\xi)M$ and $\mathrm{Viol}(y)>(\nu+\xi)M$ for every $y\in\{\pm1\}^n$ with
$\langle y,x^*\rangle\le\rho_0n$. Consequently every estimator $\hat x$ with $\mathrm{Viol}(\hat x)\le(\nu+\xi)M$, in particular every
minimizer of $\mathrm{Viol}$, satisfies $\langle\hat x,x^*\rangle>\rho_0n$ with probability $1-o(1)$.
\end{theorem}

Theorem~\ref{thm:it} is the last assertion. The main estimate is a Chernoff bound for the joint law of $\mathrm{Viol}(y)$ and $M$.

\begin{lemma}\label{lem:joint-chernoff}
Fix $x^*$ and $y$, let $F:=\{v:y_v\ne x^*_v\}$, and let $\bar p$ be the average over all slots $S$ of $p_S:=\nu$ if
$|S\cap F|$ is even and $p_S:=1-\nu$ if it is odd. Let $0<a<\bar p$ and $0<\eps<\alpha$ satisfy
$\KL(a\|\bar p)\ge\ln\frac\alpha{\alpha-\eps}$. Then
\[
\Pp\bigl(\mathrm{Viol}(y)\le aM\ \text{and}\ M\ge(\alpha-\eps)n\bigm|x^*\bigr)\le\exp\bigl(-(\alpha-\eps)n\,\KL(a\|\bar p)\bigr).
\]
\end{lemma}

\begin{proof}
Given $x^*$, the slots are independent (Lemma~\ref{lem:latent}). A present clause on $S$ counts in $\mathrm{Viol}(y)$ exactly when
$\chi_S(t_S)\,(-1)^{|S\cap F|}=-1$, because $q_{S,v}y_v=t_{S,v}x^*_vy_v$ and $x^*_vy_v=-1$ exactly for $v\in F$; this has
probability $p_S$. If $\bar p=1$, then every present clause counts, so $\mathrm{Viol}(y)=M>aM$ whenever $M\ge(\alpha-\eps)n>0$, and the
event is empty; this happens only for $\nu=0$ and $y=-x^*$. Assume therefore $\bar p<1$. For $s,s'\ge0$ and
$m_0:=(\alpha-\eps)n$, the indicator of the event is at most
$\exp(-s(\mathrm{Viol}(y)-aM)+s'(M-m_0))$. With $\phi(s):=1-\bar p+\bar pe^{-s}$, independence and $1+x\le e^x$ give
\[
\E\bigl[e^{-s\mathrm{Viol}(y)+(sa+s')M}\bigm|x^*\bigr]=\prod_S\Bigl(1-\pi+\pi e^{sa+s'}\bigl(1-p_S+p_Se^{-s}\bigr)\Bigr)\le\exp\Bigl(\alpha n\bigl(e^{sa+s'}\phi(s)-1\bigr)\Bigr),
\]
since $\pi\binom n3=\alpha n$. Take $s=\ln\frac{\bar p(1-a)}{a(1-\bar p)}>0$, for which a direct computation gives
$sa+\ln\phi(s)=-\KL(a\|\bar p)$, and $s'=\ln\beta+\KL(a\|\bar p)\ge0$ with $\beta:=(\alpha-\eps)/\alpha$. Then
$e^{sa+s'}\phi(s)=\beta$, and the probability is at most
$\exp\bigl(-\eps n-m_0(\ln\beta+\KL(a\|\bar p))\bigr)$. Finally $-\eps-(\alpha-\eps)\ln\beta\le0$, because
$-\ln(1-x)\le x/(1-x)$ with $x=\eps/\alpha$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:it-strong}]
\emph{Parameters.} The hypothesis says $\alpha \KL(\nu\|\frac12)>\ln2$; in particular $\nu<\frac12$. By continuity of $\KL$ at
$(\nu,\frac12)$ we may fix $\eps,\xi,\rho_0,\zeta>0$ so small that, with $b:=\frac12-\frac{1-2\nu}2\rho_0^3-\zeta$,
\[
\nu+\xi<b,\qquad(\alpha-\eps)\,\KL(\nu+\xi\|b)\ge\ln2+c\quad\text{for some }c>0,\qquad \KL(\nu+\xi\|b)\ge\ln\tfrac\alpha{\alpha-\eps}.
\]

\emph{Far assignments have many violated checks on average.} Let $y$ satisfy $\langle y,x^*\rangle=(1-2\theta)n\le\rho_0n$,
where $\theta=|F|/n$. For three independent uniform elements of $[n]$, the probability that an odd number lies in $F$ is
$\frac12(1-(1-2\theta)^3)$, and a uniform three-element set differs from such a triple by at most $3/n$ in total
variation. Since $(1-2\theta)^3\le\rho_0^3$, the fraction of slots with $|S\cap F|$ odd is at least $\frac12(1-\rho_0^3)-3/n$,
and therefore $\bar p=\nu+(1-2\nu)\cdot(\text{that fraction})\ge b$ once $n\ge3/\zeta$.

\emph{Union bound.} Since $\KL(\nu+\xi\|\cdot)$ is increasing on $(\nu+\xi,1)$, Lemma~\ref{lem:joint-chernoff} with
$a=\nu+\xi$ gives, for each such $y$,
$\Pp(\mathrm{Viol}(y)\le(\nu+\xi)M,\ M\ge(\alpha-\eps)n\mid x^*)\le e^{-(\ln2+c)n}$. Summing over at most $2^n$ assignments $y$, the
probability that some far $y$ has $\mathrm{Viol}(y)\le(\nu+\xi)M$ while $M\ge(\alpha-\eps)n$ is at most $e^{-cn}$.

\emph{The planted assignment and the clause count.} The variable $M$ has mean $\alpha n$ and variance at most $\alpha n$,
so $\Pp(M<(\alpha-\eps)n)\le\alpha/(\eps^2n)\to0$ by Chebyshev's inequality. Similarly
$\mathrm{Viol}(x^*)-(\nu+\xi)M=\sum_Sh_S(\1\{\chi_S(t_S)=-1\}-\nu-\xi)$ is a sum of independent terms with mean $-\xi\alpha n$ and
variance at most $\alpha n$, so $\Pp(\mathrm{Viol}(x^*)>(\nu+\xi)M)\le1/(\xi^2\alpha n)\to0$. Together with the union bound this
proves the first assertion. If $\mathrm{Viol}(\hat x)\le(\nu+\xi)M$ and the first assertion holds, then $\langle\hat x,x^*\rangle>\rho_0n$;
a minimizer of $\mathrm{Viol}$ satisfies $\mathrm{Viol}(\hat x)\le \mathrm{Viol}(x^*)$.
\end{proof}

\begin{remark}\label{rem:it-remarks}
(i) The proof gives the sign of $x^*$ as well: the far set $\{\langle y,x^*\rangle\le\rho_0n\}$ contains $-x^*$. This is
consistent with the symmetry at $p_0=0$, where $\nu=\frac12$ and the hypothesis fails.
(ii) The proof uses only that the parities $\chi_S(t_S)$ of present clauses are independent, equal to $-1$ with
probability $\nu$, and independent of the slots. For the $\eta$-resampled law the parity fails with probability
$\nu_\eta=(1-\eta)\nu+\eta/2$, and the same statement holds with $\nu_\eta$ in place of $\nu$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:gap}]
For $p_0\in[0,\frac14)$ and $\eta=0$, the condition $\alpha>\alpha^+_{\rm IT}(p_0)$ is the hypothesis of
Theorem~\ref{thm:it-strong}, and $\alpha<\alpha_{\rm KS}(p_0)$ is $\kappa<1$, so Corollary~\ref{cor:below-ks} applies.
\end{proof}

The function $\alpha^+_{\rm IT}$ is continuous and strictly decreasing on $(0,\frac14]$, because $\nu$ decreases and $h$
increases on $[0,\frac12]$, while $\alpha_{\rm KS}$ is continuous and strictly increasing on $[0,\frac14)$. At the endpoints,
$\alpha^+_{\rm IT}(p_0)\to\infty$ as $p_0\to0$ (where $\nu\to\frac12$), while $\alpha_{\rm KS}(0)=\frac32$; and
$\alpha^+_{\rm IT}(p_0)\to1$ as $p_0\to\frac14$ (where $\nu\to0$), while $\alpha_{\rm KS}(p_0)\to\infty$. So there is a unique
$p_*\in(0,\frac14)$ with $\alpha^+_{\rm IT}(p_*)=\alpha_{\rm KS}(p_*)$, and the window of Corollary~\ref{cor:gap} is nonempty exactly
for $p_0\in(p_*,\frac14)$. Numerically $p_*\approx0.1212098$ and $\alpha_{\rm KS}(p_*)\approx5.6520$. At a fixed density $\alpha$ the window is
$p_0>\max\{p_{\rm IT}(\alpha),p_{\rm KS}(\alpha)\}$, where $p_{\rm KS}(\alpha)=\frac14(1-\sqrt{3/(2\alpha)})$ and $p_{\rm IT}(\alpha)$
solves $\alpha^+_{\rm IT}(p_0)=\alpha$; at $\alpha=4.3$ these are $p_{\rm KS}\approx0.10234$ and $p_{\rm IT}\approx0.13799$.

\begin{remark}[the pair estimand]\label{rem:pair}
Corollary~\ref{cor:gap} compares weak recovery of the vector $x^*$ with low-degree estimation of $x_1^*x_2^*$. Both can be
stated for the pair estimand. Let $\hat x$ be a minimizer of $\mathrm{Viol}$ (chosen by a fixed rule) and
$f_{ab}:=\rho_0^2\hat x_a\hat x_b$. Since
\[
\frac1{n(n-1)}\sum_{a\ne b}\hat x_a\hat x_bx^*_ax^*_b=\frac{\langle\hat x,x^*\rangle^2-n}{n(n-1)},
\]
which is at least $\rho_0^2-1/(n-1)$ when $\langle\hat x,x^*\rangle\ge\rho_0n$ and at least $-1/(n-1)$ always, the average over pairs of
$\E(f_{ab}-x^*_ax^*_b)^2$ is at most $1-\rho_0^4+o(1)$. By the relabelling symmetry, the unrestricted minimum mean squared
error for $x_1^*x_2^*$ is the same for every pair, so it is at most $1-\rho_0^4+o(1)$, while
$\MMSE_{\le D}(x_1^*x_2^*)=1-o(1)$ for $D\le n^\delta$.
\end{remark}

%% file: sec-discussion.tex
\section{Discussion and open problems}\label{sec:discussion}

\subsection{Why the planted normalization matters}

The null-normalized correlation of Remark~\ref{rem:null} is explicit, and its path part already has the KS
threshold. The whole difficulty of Theorem~\ref{thm:main} lies in the planted normalization. The following example
shows that the two second moments are not comparable for satisfiable plantings, so the null computation cannot simply
be transferred.

\begin{remark}[no reverse domination]\label{rem:N1}
Let $A$ be a 3-CNF on distinct triples of variables that is unsatisfiable, embed it into fixed slots, and let
$f_A:=\prod_{S\in A}\1\{Y_S=q^A_S\}$, where $q^A_S$ are the signs of $A$. Then $f_A\in V_{\le|A|}$ and
$\E_{\rm null}f_A^2=(\pi/8)^{|A|}>0$. For $\eta=0$, every clause present under $\Pp$ is satisfied by $x^*$, so $f_A=0$
almost surely and $\E_\Pp f_A^2=0$. Hence no inequality $\E_\Pp f^2\ge c\,\E_{\rm null}f^2$ with $c>0$ holds on $V_{\le|A|}$. An
example with $|A|=12$ on the variables $a,\dots,f$ is
\[
\begin{gathered}
(a\vee b\vee\bar c)(a\vee\bar b\vee d)(a\vee b\vee\bar e)(\bar a\vee c\vee d)(\bar a\vee\bar c\vee e)(\bar a\vee\bar d\vee\bar e)\\
(\bar a\vee\bar e\vee f)(b\vee c\vee e)(\bar b\vee c\vee f)(\bar b\vee\bar d\vee\bar f)(\bar c\vee\bar d\vee f)(\bar c\vee\bar e\vee\bar f).
\end{gathered}
\]
It is unsatisfiable: if $a$ and $c$ are true, the clauses force $e$ and $f$ true, violating the last clause; if $a$ is
true and $c$ false, they force $d$, then $\bar e$, $b$ and $f$, violating $(\bar b\vee\bar d\vee\bar f)$; if $a$ is false and $b$
true, they force $d$, $\bar f$ and $c$, violating $(\bar c\vee\bar d\vee f)$; and if $a$ and $b$ are false, they force $\bar c$
and $\bar e$, violating $(b\vee c\vee e)$. Theorem~\ref{thm:main} is consistent with this: the certificate is a one-sided
bound under $\Pp$ (Lemma~\ref{lem:certificate}), and never compares the two norms. Such a block, with twelve slots on six
variables, has excess $19$ and enters~\eqref{eq:corr-sum} with weight of order $n^{-20}$.
\end{remark}

A related point concerns which blocks contribute. One might guess that the certificate norm of a block is controlled by
its null-normalized contribution, the sum over $\gamma\in I^+$ supported on that block. This fails. The block
$B=\{\{1,2,3\},\{1,2,4\}\}$ supports no $\gamma\in I^+$: the vertices $3$ and $4$ lie in one slot each, so they must be
absent from the characters, which forces $U_S=\{1,2\}$ on both slots and $\partial\gamma=\emptyset$. Yet the block is
good, and with $x_i=\lambda_\eta\eps_i$ the two single-slot posterior means, $m_B=\tanh(\artanh x_1+\artanh x_2)$, so that
$g_B=m_B-x_1-x_2=-x_1x_2(x_1+x_2)/(1+x_1x_2)$, which is nonzero when $\eps_1=\eps_2$. Interference between feature
assignments sharing slots is what the closed form of Proposition~\ref{prop:mobius} organizes.

\subsection{Open problems}

\paragraph{The global sign.} For $p_0>0$ the planting is not symmetric under $x^*\mapsto-x^*$, and the sign is
identifiable: Theorem~\ref{thm:it-strong} recovers it whenever it applies. Proposition~\ref{prop:gauge} and
Lemma~\ref{lem:pi-removal} have verbatim analogues in the sector $\partial\gamma=\{1\}$, with $\Corr_{\le D}(x_1^*)^2$ in
place of $\Corr_{\le D}(x_1^*x_2^*)^2$. At $p_0=0$ this sector carries no correlation, since every $\gamma$ with
$\partial\gamma=\{1\}$ has a slot with $|U_S|$ odd, and all odd-order Fourier coefficients vanish.

\begin{conjecture}[signed sector]\label{conj:signed}
Let $p_0\in(0,\frac14)$, $\eta\in[0,1)$ and $\kappa_\eta\le1$. There are $\delta,C>0$ such that for all large $n$ and
$1\le D\le n^\delta$,
\[
\Corr_{\le D}(x_1^*)^2\le\frac Cn\Bigl(\sum_{t=0}^D\kappa_\eta^t\Bigr)^2 .
\]
\end{conjecture}

The natural route replaces $m_C$ by $\E[x_1^*\mid\text{signs on }C]$ in~\eqref{eq:mobius} and redefines good blocks
relative to the single special vertex $1$. The leading blocks then contain one branch slot, which passes on the
correlation through the cubic coefficient $\tau_\eta$: a slot $\{1,a,b\}$ closed by a chain from $a$ to $b$, or a slot
$\{a,b,c\}$ joined to $1$ by a chain from $1$ to $a$ and closed by a chain from $b$ to $c$. The two independent chain
lengths in the second shape account, heuristically, for the square in the conjecture. These blocks need their own count, and the
piece expansion must allow an odd boundary at $1$. We have not carried this out.

\paragraph{Above the threshold.} For the stochastic block model, the bound of Sohn and Wein is matched by a low-degree
upper bound above the KS threshold, based on self-avoiding walks~\cite{HopkinsSteurer2017},
\cite[Theorem~2.8(b)]{SohnWein2025}. Here the algorithm of Liu, Mohanty and Raghavendra supplies the positive side for
polynomial-time algorithms when $\kappa_\eta>1$, for their ordered-triple variant of the model
(Section~\ref{sec:known}), and we expect a low-degree counterpart.

\begin{problem}[the complement]\label{prob:complement}
Show that if $\kappa_\eta>1$, then there are constants $C,c>0$ such that, for all large $n$,
\[
\Corr_{\le C\log n}(x_1^*x_2^*)\ge c .
\]
A natural candidate is a count of self-avoiding chains of clauses from $1$ to $2$; the work lies in computing its planted
variance.
\end{problem}

\paragraph{Other planted constraint satisfaction problems.} The model-specific inputs to the proof are the gauge
covariance of the clause law, its nonnegativity, the vanishing of its first-order Fourier coefficients (used in
Lemma~\ref{lem:invariance} and Lemma~\ref{lem:chain}), and the three-uniform block combinatorics of
Section~\ref{sec:blocks}. Each of these has an evident analogue for $k$-uniform plantings with vanishing first-order and
nonvanishing second-order Fourier coefficients, and for larger alphabets with a group action. We expect the mechanism to
transfer, but we have not checked the details.

\begin{problem}[general zero-field plantings]\label{prob:general}
Extend Theorem~\ref{thm:main} to planted $k$-uniform constraint satisfaction problems whose clause law has zero field,
with the threshold given by the KS parameter of the associated branching process.
\end{problem}

\subsection{Scope of low-degree evidence}\label{sec:scope}

Low-degree lower bounds are evidence of computational hardness, not proofs. Mao has shown that the polynomial-time
low-degree conjecture, in its standard form for testing against a uniform null after noise, is false: for each fixed
integer $r\ge3$ there are examples whose low-degree advantage vanishes up to degree $\Theta((\log n)^{r-1})$ but which
are solved in linear time after noise~\cite{Mao2026}. This does not contradict a
statement at degree $n^\delta$, but it is a reminder of what such bounds do and do not prove. Two further caveats apply
here. First, the exact parity point $p_0=\frac14$, where Gaussian elimination succeeds~\cite[Section~4.3.3]{Kunisky2024},
is excluded from Theorem~\ref{thm:main} and Corollary~\ref{cor:gap} for the reason given in Section~\ref{sec:intro-gap}, and our
constants degenerate as $p_0\to\frac14$. For $p_0<\frac14$ the exact planting still has hard constraints, and its $\eta$-resampled
versions are the noise-robust analogues to which Theorem~\ref{thm:main} equally applies. Second, Koehler and Mossel give
tree models with $N$ leaves and bounded arity in which nontrivial reconstruction of the root is possible by a simple
polynomial-time algorithm that is robust to noise, but not by polynomials of degree $N^c$, for a constant $c>0$ depending
only on the arity~\cite{KoehlerMossel2022}. Near the parity point the planting has parity structure, and we cannot
exclude that structure of the kind exploited in such examples is present.

Finally, low-degree bounds for detection can be turned into lower bounds for recovery by polynomial-time algorithms,
conditionally on a low-degree heuristic for an auxiliary testing problem, through the algorithmic-contiguity framework
of Li~\cite{Li2026}, which has been applied to graph models; Ding, Hua, Slot and Steurer derive sharp computational
thresholds for the stochastic block model from the low-degree conjecture~\cite{DHSS2025}. Combining such a framework with
Kunisky's bound would give a conditional statement for the present model. We have not pursued this. Theorem~\ref{thm:main}
is unconditional, but it concerns low-degree polynomials only.

%% file: refs.tex
{\small\raggedright

}